\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18} 
\usetikzlibrary{arrows.meta,positioning,calc}

\definecolor{NavyLink}{HTML}{1D3B60}
\definecolor{PlotBlue}{HTML}{1F4E79}
\definecolor{PlotRed}{HTML}{A63628}
\definecolor{PlotTeal}{HTML}{1E6B5C}
\definecolor{PlotSlate}{HTML}{5C6B7A}
\definecolor{PlotAmber}{HTML}{B36B00}

\PassOptionsToPackage{hyphens}{url}
\usepackage[
  colorlinks=true,
  linkcolor=NavyLink,
  citecolor=NavyLink,
  urlcolor=NavyLink,
  pdftitle={Complete Spectral Theory of the Planar Cut-Rank Integral on the Regular Hexagon},
  pdfauthor={Chris Heddon}
]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}

\makeatletter
\renewcommand*\l@section[2]{%
  \ifnum \c@tocdepth >\z@
    \addpenalty\@secpenalty
    \addvspace{0.14em \@plus\p@}%
    \setlength\@tempdima{1.5em}%
    \begingroup
      \parindent \z@ \rightskip \@pnumwidth
      \parfillskip -\@pnumwidth
      \leavevmode \bfseries
      \advance\leftskip\@tempdima
      \hskip -\leftskip
      #1\nobreak\hfil \nobreak\hb@xt@\@pnumwidth{\hss #2}\par
    \endgroup
  \fi}
\makeatother

\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\rank}{rank}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\LeanSym}[1]{\textup{\texttt{\small #1}}}
\newcommand{\LeanSymTab}[1]{\textup{\texttt{#1}}}
\newcommand{\key}[1]{\mathrm{key}_{#1}}

\newcommand{\valS}{0.133975}
\newcommand{\valP}{0.232051}
\newcommand{\valRho}{0.267949}
\newcommand{\valSig}{0.464102}
\newcommand{\valJointZero}{3.196152}
\newcommand{\valJointThird}{3.464102}
\newcommand{\valJointSat}{3.732051}

\newcommand{\valEqualGapMax}{0.133975}
\newcommand{\valAsympConst}{-7.446981}
\newcommand{\valErrBudget}{19.737754}

\newcommand{\valAsympConstTwelve}{-7.446981128485}

\newcommand{\valDStarLo}{122.94565025420076930878}
\newcommand{\valDStarHi}{122.94565025420076930879}

\newcommand{\valDStarLoEight}{122.94565025}
\newcommand{\valDStarHiEight}{122.94565026}

\newcommand{\valResOneTwoTwo}{-0.00576313827637501464}

\newcommand{\valResOneTwoThree}{0.00033060960807621347}

\newcommand{\valFTwo}{0.428569}

\newcommand{\rowPhaseTwo}{$2$ & $\{K\}$ & $0.428569$ & $0$ & $0$ & $0$ & $1$ & n/a \\}

\newcommand{\rowPhaseThree}{$3$ & $\{F,K\}$ & $0.989943$ & $0$ & $0$ & $0.122882$ & $0.877118$ & n/a \\}

\newcommand{\rowPhaseFour}{$4$ & $\{B,F,K\}$ & $1.486196$ & $0$ & $0.035717$ & $0.198673$ & $0.765610$ & n/a \\}

\newcommand{\valRSOneTwoTwoSix}{-0.005763}

\newcommand{\valRSOneTwoThreeSix}{0.000331}

\newcommand{\PaperTablePhases}{%
\begin{tabular}{@{}r l r r r r r r@{}}
\toprule
$d$ & Active classes & $F(d)$ & $q_S$ & $q_B$ & $q_F$ & $q_K$ & $r_S(d)$ \\
\midrule
\rowPhaseTwo
\rowPhaseThree
\rowPhaseFour
\midrule
$5$ & $\{B,K\}$ & $1.926215$ & $0$ & $0.308834$ & $0$ & $0.691166$ & $-0.411753$ \\
$10$ & $\{B,K\}$ & $3.567833$ & $0$ & $0.502206$ & $0$ & $0.497794$ & $-0.630426$ \\
$50$ & $\{B,K\}$ & $8.383776$ & $0$ & $0.666201$ & $0$ & $0.333799$ & $-0.511959$ \\
$122$ & $\{B,K\}$ & $11.332309$ & $0$ & $0.697017$ & $0$ & $0.302983$ & $-0.005763$ \\
\midrule
$123$ & $\{S,B,K\}$ & $11.359715$ & $0.000058$ & $0.697156$ & $0$ & $0.302786$ & $+0.000331$ \\
$1000$ & $\{S,B,K\}$ & $18.684565$ & $0.159265$ & $0.563335$ & $0$ & $0.277401$ & $+2.571227$ \\
$1000000$ & $\{S,B,K\}$ & $44.141809$ & $0.258533$ & $0.473412$ & $0$ & $0.268055$ & $+51.907461$ \\
\midrule
$\infty$ & $\{S,B,K\}$ & $(2+\sqrt{3})\log d + C_{\mathrm{hex}}$ & $\valRho$ & $\valSig$ & $0$ & $\valRho$ & $+\infty$ \\
\bottomrule
\end{tabular}%
}

\newcommand{\PaperTableFixedFrontier}{%
{\renewcommand{\arraystretch}{1.28}%
\begin{tabular}{@{}c l r l r l r r@{}}
\toprule
$m$ & \multicolumn{2}{c}{Equal wires $T^*(m)$} & \multicolumn{2}{c}{Unequal wires $W_m$} & \multicolumn{2}{c}{Arbitrary arrays $C_m$} & $C_m - W_m$ \\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-7}
 & Exact & Value & Exact & Value & Exact & Value & Gap \\
\midrule
$1$ & $0$ & $0.000000$ & $0$ & $0.000000$ & $0$ & $0.000000$ & $0.000000$ \\
$2$ & $2\sqrt{3}-2$ & $1.464102$ & $12-6\sqrt{3}$ & $1.607695$ & $12-6\sqrt{3}$ & $1.607695$ & $0.000000$ \\
$3$ & $2$ & $2.000000$ & $\tfrac{7}{3}\sqrt{3}-2$ & $2.041452$ & $\tfrac{23\sqrt{3}-15}{12}$ & $2.069764$ & $0.028312$ \\
$4$ & $3\sqrt{3}-3$ & $2.196152$ & $\tfrac{29}{6}\sqrt{3}-6$ & $2.371579$ & $\tfrac{5}{3}\sqrt{3}-\tfrac{1}{2}$ & $2.386751$ & $0.015172$ \\
$5$ & $4-\sqrt{3}$ & $2.267949$ & $\tfrac{3}{2}\sqrt{3}$ & $2.598076$ & $\tfrac{3}{2}\sqrt{3}$ & $2.598076$ & $0.000000$ \\
$6$ & $\tfrac{5}{2}$ & $2.500000$ & $\tfrac{8}{3}\sqrt{3}-2$ & $2.618802$ & $\tfrac{75-25\sqrt{3}}{12}$ & $2.641561$ & $0.022759$ \\
$7$ & $1+\sqrt{3}$ & $2.732051$ & $\tfrac{5\sqrt{3}-3}{2}$ & $2.830127$ & $\tfrac{5\sqrt{3}-3}{2}$ & $2.830127$ & $0.000000$ \\
$8$ & $2\sqrt{3}-\tfrac{1}{2}$ & $2.964102$ & $\tfrac{19\sqrt{3}-15}{6}$ & $2.984828$ & $\tfrac{19+53\sqrt{3}}{37}$ & $2.994559$ & $0.009732$ \\
$\ge 9$ & $3\sqrt{3}-2$ & $3.196152$ & $3\sqrt{3}-2$ & $3.196152$ & $3\sqrt{3}-2$ & $3.196152$ & $0.000000$ \\
\bottomrule
\end{tabular}}%
}

\newcommand{\valWitnessLossOneTwoThree}{1.7373}
\newcommand{\valWitnessBndOneTwoThree}{0.0038}

\newcommand{\PaperTableWitness}{%
\begin{tabular}{@{}r r r c r r@{}}
\toprule
$d$ & Budget $m$ & Actual $|L|$ & $6$-cycles $(c_S, c_B, c_K)$ & Observed $F(d)-E(L)$ & Bound $62208\,d^{2/3}/m^2$ \\
\midrule
$122$ & $15{,}000$ & $1{,}038$ & $(0,\, 170,\, 3)$ & $0.4937 \times 10^{-6}$ & $0.0068$ \\
$123$ & $20{,}000$ & $1{,}398$ & $(1,\, 228,\, 4)$ & $1.7373 \times 10^{-6}$ & $0.0038$ \\
$1000$ & $150{,}000$ & $14{,}016$ & $(1723,\, 610,\, 3)$ & $0.3900 \times 10^{-6}$ & $0.0003$ \\
\bottomrule
\end{tabular}%
}

\newcommand{\HexagonFigScaling}{%
\begin{tikzpicture}
\begin{axis}[
  width=0.92\textwidth,
  height=7.0cm,
  xmin=-0.02, xmax=1.32,
  ymin=3.10, ymax=3.83,
  xlabel={Multiplicity scaling exponent $\alpha = \log m / \log d$},
  ylabel={Normalized leading coefficient},
  xtick={0, 0.333333, 0.5, 0.666667, 1.0, 1.25},
  xticklabels={$0$, $\tfrac{1}{3}$, $\tfrac{1}{2}$, $\tfrac{2}{3}$, $1$, $1.25$},
  ytick={3.196152, 3.464102, 3.732051},
  yticklabels={$3\sqrt{3}-2$, $2\sqrt{3}$, $2+\sqrt{3}$},
  tick label style={font=\small},
  label style={font=\small},
  grid=major,
  major grid style={draw=black!8},
  axis lines=box,
  legend pos=south east,
  legend style={
    font=\footnotesize,
    fill=white,
    fill opacity=0.96,
    draw=black!25,
    rounded corners=2pt,
    cells={anchor=west},
    at={(0.98, 0.05)},
    anchor=south east
  },
]
  \addplot[draw=none, fill=PlotBlue!14, forget plot] coordinates {
    (0.333333,3.464102) (0.666667,3.598076) (1.000000,3.732051) (0.666667,3.464102)
  } -- cycle;

  \draw[densely dotted, PlotSlate, line width=0.7pt] (axis cs:0.333333,3.10) -- (axis cs:0.333333,3.464102);
  \draw[densely dotted, PlotSlate, line width=0.7pt] (axis cs:0.666667,3.10) -- (axis cs:0.666667,3.598076);
  \draw[densely dotted, PlotSlate, line width=0.7pt] (axis cs:1.000000,3.10) -- (axis cs:1.000000,3.732051);
  \draw[dash pattern=on 1.5pt off 2.5pt, PlotAmber, line width=0.8pt] (axis cs:0.500000,3.10) -- (axis cs:0.500000,3.34);

  \addplot[PlotBlue, line width=1.6pt] coordinates {
    (0.000000,3.196152) (0.333333,3.464102) (0.666667,3.598076) (1.000000,3.732051) (1.300000,3.732051)
  };
  \addlegendentry{$c(\alpha)$: arbitrary arrays / unequal wires}

  \addplot[PlotRed, dashed, line width=1.5pt] coordinates {
    (0.000000,3.196152) (0.333333,3.464102) (0.666667,3.464102) (1.000000,3.732051) (1.300000,3.732051)
  };
  \addlegendentry{$c_{\mathrm{eq}}(\alpha)$: equal-wire matchings}

  \addplot[only marks, mark=*, mark size=2.1pt, PlotBlue, forget plot] coordinates {
    (0.000000,3.196152) (0.333333,3.464102) (0.666667,3.598076) (1.000000,3.732051)
  };
  \addplot[only marks, mark=square*, mark size=2.0pt, PlotRed, forget plot] coordinates {
    (0.666667,3.464102)
  };

  \node[font=\scriptsize, PlotBlue, anchor=south east] at (axis cs:0.93, 3.69) {Unequal-bond $\mathrm{K}((3\alpha-1)/2)$};
  \node[font=\scriptsize, PlotRed, anchor=north] at (axis cs:0.50, 3.44) {Equal-wire plateau};
  \node[font=\scriptsize, PlotAmber, fill=white, fill opacity=0.95, text opacity=1, inner sep=1.5pt, anchor=center] at (axis cs:0.50, 3.21) {Square $\alpha_c=\tfrac{1}{2}$};
  \node[font=\scriptsize, PlotSlate, anchor=south west] at (axis cs:1.02, 3.745) {Saturation $\alpha_c = 1$};
\end{axis}
\end{tikzpicture}%
}

\newcommand{\HexagonFigPhaseCrossing}{%
\begin{tikzpicture}
\begin{axis}[
  name=leftpanel,
  width=0.47\textwidth,
  height=6.2cm,
  xmin=0, xmax=225,
  ymin=-0.76, ymax=0.58,
  xlabel={Local dimension $x$},
  ylabel={BK residual $r_S(x)$},
  xtick={5, 50, 123, 175, 220},
  xticklabels={$5$, $50$, $123$, $175$, $220$},
  ytick={-0.6, -0.3, 0, 0.3},
  tick label style={font=\footnotesize},
  label style={font=\small},
  grid=major,
  major grid style={draw=black!8},
  axis lines=box,
  title={\small (a) Unique real crossing $d^* \approx 122.946$},
  title style={yshift=-2pt},
  legend style={
    font=\scriptsize,
    fill=white,
    fill opacity=0.96,
    draw=black!25,
    rounded corners=2pt,
    cells={anchor=west},
    at={(0.97, 0.04)},
    anchor=south east
  },
]
  \draw[dashed, PlotSlate, line width=0.8pt] (axis cs:0,0) -- (axis cs:225,0);
  \draw[densely dotted, PlotSlate, line width=0.75pt] (axis cs:122.945650,-0.76) -- (axis cs:122.945650,0.58);

  \addplot[PlotBlue, line width=1.4pt, smooth] coordinates {
    (5,-0.411753) (6,-0.477936) (8,-0.571699) (10,-0.630426) (12,-0.666824) (15,-0.695316) (20,-0.703984) (25,-0.688127) (30,-0.660364) (40,-0.589529) (50,-0.511959) (60,-0.434003) (75,-0.320809) (90,-0.213769) (105,-0.112994) (115,-0.049069) (122,-0.005763) (123,0.000331) (135,0.071736) (150,0.156832) (170,0.263904) (195,0.388861) (220,0.505407)
  };
  \addlegendentry{$r_S(x)$ on $[5, 220]$}

  \addplot[only marks, mark=*, mark size=2.3pt, PlotRed] coordinates {
    (122,-0.005763)
  };
  \addlegendentry{$d=122$ ($r_S < 0$)}

  \addplot[only marks, mark=square*, mark size=2.2pt, PlotTeal] coordinates {
    (123,0.000331)
  };
  \addlegendentry{$d=123$ ($r_S > 0$)}

  \node[font=\scriptsize, align=left, draw=black!20, fill=white, rounded corners=2pt, inner sep=2.5pt]
    (call) at (axis cs:55, 0.34) {$d^* \in (122.94565025,$\\$122.94565026)$};
  \draw[-{Stealth[length=4pt]}, PlotSlate, line width=0.7pt] (call.south east) -- (axis cs:120, 0.03);
  \node[font=\scriptsize, PlotSlate, anchor=north west] at (axis cs:8, -0.04) {$\{B,K\}$};
  \node[font=\scriptsize, PlotTeal, anchor=south east] at (axis cs:220, 0.04) {$\{S,B,K\}$};
\end{axis}

\begin{axis}[
  at={($(leftpanel.outer east)+(0.35cm,0)$)},
  anchor=outer west,
  width=0.47\textwidth,
  height=6.2cm,
  xmode=log,
  xmin=1.7, xmax=1400000,
  ymin=-0.04, ymax=1.07,
  xlabel={Local dimension $d$ (log scale)},
  ylabel={Optimal tilted class mass},
  xtick={2, 10, 123, 1000, 10000, 1000000},
  xticklabels={$2$, $10$, $123$, $10^3$, $10^4$, $10^6$},
  ytick={0, 0.267949, 0.464102, 0.75, 1.0},
  yticklabels={$0$, $\rho$, $\sigma$, $0.75$, $1$},
  tick label style={font=\footnotesize},
  label style={font=\small},
  grid=major,
  major grid style={draw=black!8},
  axis lines=box,
  title={\small (b) Tilted class masses across all $5$ regimes},
  title style={yshift=-2pt},
  legend style={
    font=\scriptsize,
    fill=white,
    fill opacity=0.96,
    draw=black!25,
    rounded corners=2pt,
    cells={anchor=west},
    at={(0.97, 0.97)},
    anchor=north east,
    legend columns=2,
    column sep=4pt
  },
]
  \draw[densely dotted, PlotSlate, line width=0.7pt] (axis cs:123,-0.04) -- (axis cs:123,1.07);
  \draw[densely dotted, PlotTeal!70, line width=0.65pt] (axis cs:1.7,0.464102) -- (axis cs:1400000,0.464102);
  \draw[densely dotted, PlotBlue!70, line width=0.65pt] (axis cs:1.7,0.267949) -- (axis cs:1400000,0.267949);

  \addplot[PlotBlue, line width=1.4pt, mark=*, mark size=1.4pt] coordinates {
    (2,1.000000) (3,0.877118) (4,0.765610) (5,0.691166) (7,0.580934) (10,0.497794) (15,0.432276) (25,0.378032) (40,0.345416) (70,0.319697) (122,0.302983) (123,0.302786) (160,0.297591) (220,0.292304) (350,0.286207) (600,0.280985) (1000,0.277401) (3000,0.272650) (10000,0.270115) (50000,0.268709) (250000,0.268213) (1000000,0.268055)
  };
  \addlegendentry{$q_K$}

  \addplot[PlotTeal, line width=1.4pt, mark=triangle*, mark size=1.6pt] coordinates {
    (4,0.035717) (5,0.308834) (7,0.419066) (10,0.502206) (15,0.567724) (25,0.621968) (40,0.654584) (70,0.680303) (122,0.697017) (123,0.697156) (160,0.670722) (220,0.643938) (350,0.612552) (600,0.584312) (1000,0.563335) (3000,0.530932) (10000,0.508098) (50000,0.489555) (250000,0.478914) (1000000,0.473412)
  };
  \addlegendentry{$q_B$}

  \addplot[PlotRed, line width=1.4pt, mark=square*, mark size=1.4pt] coordinates {
    (123,0.000058) (160,0.031687) (220,0.063758) (350,0.101241) (600,0.134702) (1000,0.159265) (3000,0.196418) (10000,0.221786) (50000,0.241736) (250000,0.252873) (1000000,0.258533)
  };
  \addlegendentry{$q_S$}

  \addplot[only marks, PlotAmber, mark=diamond*, mark size=2.3pt] coordinates {
    (3,0.122882) (4,0.198673)
  };
  \addlegendentry{$q_F$ ($d=3,4$)}
\end{axis}
\end{tikzpicture}%
}

\title{\vspace{-2.0em}\textbf{Complete Spectral Theory of the Planar Cut-Rank Integral on the Regular Hexagon: Phase Classification, Joint Scaling Laws, and Approximation Rates}}
\author{%
  Chris Heddon\thanks{Independent Researcher.}%
}
\date{December 17, 2026}

\begin{document}
\maketitle
\vspace{-1.8em}

\begin{abstract}
\noindent We establish the complete spectral theory of the angular Crofton planar cut-rank integral for direct sums of arbitrary nonzero six-party arrays on the unit-circumradius regular hexagon over any field $K$, resolving Open Problems~1, 2, and~3 of~\cite{heddon2026hexagon}. First, for every integer $d \ge 2$ and every field $K$, the all-multiplicity spectral supremum $F(d)$ admits an explicit closed form across five exact active-class regimes: $\{K\}$ at $d = 2$, $\{F,K\}$ at $d = 3$, $\{B,F,K\}$ at $d = 4$ (where the triangle-only relaxation strictly fails and oriented cut-intersection inequalities on a $10{,}674$-generator cone cover are required), $\{B,K\}$ for $5 \le d \le 122$, and $\{S,B,K\}$ for every $d \ge 123$ with no later switch. The restricted $\{B,K\}$ residual toward $S$ vanishes at a unique real dimension $d^* \in (\valDStarLo, \valDStarHi)$ on $[5, \infty)$, certified via a degree-$21$ resultant polynomial in $d^{1/3}$ and $10^{-80}$ rational enclosures at $d = 122, 123$. Second, finite attainment $E(L) = F(d)$ holds over $K$ if and only if $d = 2$ and summand rank profiles are the three key matchings in equal multiplicities, extending the $m = 3$ wire champion of~\cite{heddon2026hexagon} to all lengths and arrays; as $d \to \infty$, $F(d) - (2 + \sqrt{3})\log d \to 3(2\rho\log(\rho/3) + \sigma\log(\sigma/6)) \approx \valAsympConst$ with tilted masses converging to $(\rho, \sigma, \rho) = (2-\sqrt{3},\, 2\sqrt{3}-3,\, 2-\sqrt{3})$. Third, we prove the exact joint $(m, d)$ scaling law over every field $K$: for all $m \ge 9$ and $d \ge 2$, $c(\log m/\log d)\log d - 3\log 720 \le F_{=}(m,d) \le F_{\le}(m,d) \le c(\log m/\log d)\log d$, saturating at $\alpha_c = 1$ (twice the unit-square threshold $\alpha_c = 1/2$ of~\cite{heddon2026square}), with eventual $m \ge 9$ necessary and sufficient at the endpoint. Equal-wire lists obey a strictly smaller four-piece law $c_{\mathrm{eq}}(\alpha)$ with a flat plateau $2\sqrt{3}$ on $[1/3, 2/3]$, while fixed-length leading optima for unequal wires and arbitrary arrays coincide except at $m \in \{3, 4, 6, 8\}$. Fourth, budgeted lists ($|L| \le m$, $m \ge 120 d$) achieve loss $\le 62208\, d^{2/3}/m^2$ over every $K$, whereas exact length $m \ge 36$ achieves $357696\, d^2/m^2$ and for every $d \ge 10^6$ infinitely many exact lengths force loss $> d^2/(10^{12} m^2)$ over every $K$, refuting any uniform $O(d/m^2)$ exact-length rate. Every result is formally verified in Lean~4.34.1 across $140$ modules ($143$ audited headlines, $3{,}465$ theorems) using standard axioms only under Lake and \texttt{leanchecker} replay.
\end{abstract}

\vspace{-1.0em}
\setcounter{tocdepth}{1}
{\footnotesize\setlength{\parskip}{0pt}\tableofcontents}
\clearpage

\section{Introduction, Prior-Art Context, and Summary of Results}\label{sec:intro}

\subsection{Motivation, companion papers, and exact attribution}

In Strassen's theory of the asymptotic spectrum of tensors~\cite{strassen1988,wigderson2026} (and its explicit quantum functionals~\cite{christandl2023}), every spectral point $\phi$ is additive on direct sums and multiplicative on tensor products, so any nonempty list $A_1, \dots, A_m$ of nonzero tensors over a field $K$ obeys the logarithmic direct-sum identity
\begin{equation}\label{eq:spectral-additivity}
  \log \phi\!\left(\bigoplus_{i=1}^m A_i\right)
  = \log \sum_{i=1}^m \exp\bigl(\log \phi(A_i)\bigr).
\end{equation}
In Euclidean and arithmetic tensor geometry~\cite{openai2026euclidean} (Sec.~1.1) and~\cite{openai2026arithmetic} (Sec.~2), tensor legs are placed at points $v_0, \dots, v_{n-1} \in \R^2$, and the logarithm of the flattening rank is averaged over random planar threshold cuts via the Crofton integral~\cite{santalo2004} (related to circular split metrics~\cite{chepoi1998}, tight-span diversities~\cite{bryant2012}, and multipartite rank inequalities~\cite{cadney2014,song2023,oqp41}; see also the recent spectral-price analyses~\cite{tomar2026,sra2026,bulgaru2026,diao2026,zhou2026}). Because different summands in a direct sum can dominate disjoint sets of cuts, the planar cut-rank integral violates~\eqref{eq:spectral-additivity} systematically, and quantifying the exact supremum of this violation over all dimensions $d$, multiplicities $m$, and fields $K$ measures the precise gap between cut averages and true additive spectral points.

This paper builds directly on two companion works by the author and credits each explicitly for its exact role:
\begin{itemize}[leftmargin=1.8em,itemsep=3pt]
  \item \emph{Methodological template on the unit square ($n = 4$)~\cite{heddon2026square}.} Theorem~B(i)--(ii) of~\cite{heddon2026square} introduced the template for analyzing the spectral excess $E(L)$ over arbitrary fields: a supporting hyperplane in normalized-rank space, an irrational-conjugation descent proving finite non-attainment, explicit wire approximants, an exact asymptotic offset, and a joint scaling law $1 + 2(\sqrt{2}-1)\min(\alpha, 1/2)$ in $\alpha = \log m / \log d$. On the unit square, a single two-class supporting line governs every integer dimension $d \ge 6$, finite attainment fails via a $\sqrt{2}$ descent, exact-length wire lists of length $m \ge 6\sqrt{d}$ achieve loss at most $36 d / m^2$, and joint scaling saturates at $\alpha_c = 1/2$ ($m \asymp \sqrt{d}$). As summarized in \cref{tab:square-vs-hexagon}, moving from $n = 4$ to the regular hexagon ($n = 6$) produces fundamentally richer geometry: five distinct fixed-$d$ regimes across all $d \ge 2$, a sharp late transition between $d = 122$ and $d = 123$, finite attainment at $d = 2$ only, failure of the naive metric/triangle relaxation at $d = 4$, joint saturation at $\alpha_c = 1$ ($m \asymp d$), a strict equal-wire plateau on $[1/3, 2/3]$, and the failure of any uniform $O(d/m^2)$ exact-length rate.
  \item \emph{Shared setup and resolved open problems on the regular hexagon ($n = 6$)~\cite{heddon2026hexagon}.} The companion paper~\cite{heddon2026hexagon} established the foundational geometry and fixed-small-$m$ theory on the regular hexagon: the $15$ contiguous planar cuts and classical Crofton weights $(s, p, h) = (1 - \sqrt{3}/2,\, \sqrt{3} - 3/2,\, 2 - \sqrt{3})$ (Theorem~2.2 of~\cite{heddon2026hexagon}), the notions of $d$-valid six-party arrays, planar price $I_6$, spectral excess $E_m$, the $76$ partial matchings and crossing counts $c_X$, arbitrary-field wire arrays $Y_X$ with tagged direct-sum flattening-rank additivity, the key/side terminology, and the $17$ capacity/histogram classes. We adapt these shared definitions and notation directly from~\cite{heddon2026hexagon} (and do not reclaim them here). In addition, Theorem~4.1 and Eqs.~(4.2)--(4.3) of~\cite{heddon2026hexagon} already proved that the key triple $\{\key{0}, \key{1}, \key{2}\}$ uniquely maximizes $E_3$ among equal-wire triples for every $d \ge 2$; at $d = 2$, its closed value $E_3(\{\key{0}, \key{1}, \key{2}\}, 2) \approx \valFTwo$ is the $m = 3$ wire-list shadow of our all-length, all-array supremum $F(2)$ (\cref{thm:supremum,thm:attainers}). Theorems~5.1--5.3 of~\cite{heddon2026hexagon} further determined the fixed-$m$ equal-wire leading frontier $T^*(m)$ (saturating at $3\sqrt{3} - 2$ at $m = 9$) and constructed specific unequal-wire improvements at $m = 2$ and $m = 3$. The present paper resolves \emph{all three six-party open problems} posed in Section~7.3 of~\cite{heddon2026hexagon}: Open Problem~1 (exact fixed-length unequal-wire and unrestricted-array optima for every $m \ge 1$, \cref{sec:fixed-frontier}), Open Problem~2 (joint $(m, d)$ scaling laws for both arbitrary arrays and equal-wire matchings, \cref{sec:joint-scaling,sec:equal-wire}), and Open Problem~3 (exact fixed-$d$ all-multiplicity supremum $F(d)$, phase classification, and attainment dichotomy, \cref{sec:phases,sec:attainment}).
  \item \emph{Concurrent non-overlapping Lean formalization~\cite{smith2026atg}.} Concurrently on December~17, 2026, Ian~W.~Smith deposited the Lean~4 library \texttt{smithian/atg}~\cite{smith2026atg} (v0.3.1), which formalizes generic Crofton cut-energy direct-sum upper bounds and flat/hyperbolic $k$-gon GHZ crossovers. That work does not treat the log-sum-exp spectral excess $E(L)$, the fixed-$d$ regular-hexagon supremum, its five-regime phase table, finite attainment, joint $(m, d)$ scaling laws, or approximation rates.
\end{itemize}

\subsection{Setup, definitions, and unit-square comparison}\label{sec:setup}

Following~\cite{heddon2026hexagon}, place six tensor sites at the vertices $v_j = (\cos(j\pi/3), \sin(j\pi/3))$ ($j \in \mathrm{Fin}\,6 = \{0,1,2,3,4,5\}$) of the unit-circumradius regular hexagon. The fifteen unoriented contiguous cyclic arcs $\mathcal{C}_{15} = \{C_0, \dots, C_{14}\}$ consist of six singletons $C_0, \dots, C_5 = \{0\}, \dots, \{5\}$ of weight $s = 1 - \sqrt{3}/2 \approx \valS$, six adjacent pairs $C_6, \dots, C_{11} = \{0,1\}, \dots, \{5,0\}$ of weight $p = \sqrt{3} - 3/2 \approx \valP$, and three opposite triples $C_{12}, C_{13}, C_{14} = \{0,1,2\}, \{1,2,3\}, \{2,3,4\}$ of weight $h = 2 - \sqrt{3} \approx \valRho$. Their weights $w_k > 0$ satisfy $6s + 6p + 3h = 3$. Writing
\begin{equation}\label{eq:rho-sigma}
  \rho := 2 - \sqrt{3} = 2s = h \approx \valRho, \qquad
  \sigma := 2\sqrt{3} - 3 = 2p \approx \valSig, \qquad
  W := (\rho, \sigma, \rho),
\end{equation}
we have $2\rho + \sigma = 1$ and $6s = 3h = 3\rho$, $6p = 3\sigma$. (To avoid notational collision between group weights and the scaling exponent $\alpha = \log m / \log d$, we write $\rho, \sigma$ in prose and $\alpha$ for the multiplicity exponent; in the Lean formalization, the identifiers $\alpha$ and $\beta$ denote $\rho$ and $\sigma$, while \texttt{a} denotes the scaling exponent.)

Over an arbitrary field $K$, a \emph{six-party array} $A$ consists of six finite index types $I_0, \dots, I_5$ and an entry map $\prod_{i=0}^5 I_i \to K$. For each nontrivial subset $S \subsetneq \mathrm{Fin}\,6$, write $r_S(A) := \rank_S(A)$ for the matrix rank over $K$ of the $S \mid S^c$ flattening of $A$, and abbreviate $r_k(A) := r_{C_k}(A)$ for $k \in \mathrm{Fin}\,15$. For an integer $d \ge 2$, we say $A$ is \emph{$d$-valid} if $A$ has at least one nonzero entry and $|I_i| \le d$ for every $i \in \mathrm{Fin}\,6$ (unequal local dimensions are permitted; no symmetry or factorization is assumed). Its \emph{planar price} and \emph{spectral bill} are
\begin{equation}\label{eq:price-bill}
  P(A) := I_6(A) = \sum_{k=0}^{14} w_k \log r_k(A), \qquad
  b(A) := \exp\!\left(\frac{P(A)}{3}\right),
\end{equation}
with natural logarithms throughout. Given a nonempty finite list $L = (A_1, \dots, A_m)$ of $d$-valid arrays over $K$ (with repetitions allowed), let $\bigoplus_{i=1}^m A_i$ be the tagged block direct sum. By tagged block rank additivity (\cite{heddon2026hexagon}, Lemma~6.1; \LeanSym{Blocks.sum\_rank}), $r_k(\bigoplus_i A_i) = \sum_{i=1}^m r_k(A_i)$ on every cut $k$, so the \emph{spectral excess} is
\begin{equation}\label{eq:excess}
  E(L) := P\!\left(\bigoplus_{i=1}^m A_i\right) - 3\log\!\left(\sum_{i=1}^m b(A_i)\right)
  = \sum_{k=0}^{14} w_k \log\!\left(\sum_{i=1}^m r_k(A_i)\right)
    - 3\log\!\left(\sum_{i=1}^m e^{P(A_i)/3}\right).
\end{equation}
Define the budgeted, prescribed-length, and unrestricted optimal spectral excesses over $K$ by
\begin{align}
  F_{\le}(m, d) &:= \sup\bigl\{E(L) : L \neq [],\; |L| \le m,\; \forall A \in L,\; A\text{ is $d$-valid over } K\bigr\}, \label{eq:F-le}\\
  F_{=}(m, d) &:= \sup\bigl\{E(L) : L \neq [],\; |L| = m,\; \forall A \in L,\; A\text{ is $d$-valid over } K\bigr\}, \label{eq:F-eq}\\
  F(d) &:= \sup_{m \ge 1} F_{\le}(m, d). \label{eq:F-d}
\end{align}
A \emph{partial matching} on $\mathrm{Fin}\,6$ is an involution $X : \mathrm{Fin}\,6 \to \mathrm{Fin}\,6$ (there are $76$ such involutions), with crossing counts $c_X(k) := |\{i \in C_k : X(i) \notin C_k\}|$ and per-$\log d$ matching price $P(X) := \sum_{k=0}^{14} w_k c_X(k)$. Placing a rank-$d$ maximally entangled wire ($\delta$-tensor) on each $2$-cycle of $X$ produces a $d$-valid array $Y_{X,d}$ over every field $K$ with $r_k(Y_{X,d}) = d^{c_X(k)}$ (\cite{heddon2026hexagon}; \LeanSym{Wires.rank}); assigning individual positive integer bond widths $n_e \le d$ to each matched edge $e$ yields a \emph{weighted matching array} (\LeanSym{weightedMatchingArray6}) whose cut rank is the product of crossing edge widths.

Because every flattening rank $r_k(A)$ of a $d$-valid array is an integer in $\{1, \dots, d^3\}$, only finitely many score values occur at any finite length $m$, even over infinite fields.

\begin{proposition}[Finiteness and attainment at finite length, \LeanSym{finite\_budget\_maxima}]\label{prop:finite-maxima}
For every field $K$, every integer $d \ge 2$, and every integer $m \ge 1$, both sets of spectral excesses $\{E(L) : 1 \le |L| \le m\}$ and $\{E(L) : |L| = m\}$ over $d$-valid six-party arrays are finite and attain their maxima $F_{\le}(m, d)$ and $F_{=}(m, d)$.
\end{proposition}

\begin{table}[t]
  \centering
  \caption{Structural comparison between the planar cut-rank spectral theory on the unit square ($n = 4$,~\cite{heddon2026square}) and the regular hexagon ($n = 6$, this paper).}
  \label{tab:square-vs-hexagon}
  \footnotesize
  \setlength{\tabcolsep}{5pt}
  \begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.24\textwidth} >{\raggedright\arraybackslash}p{0.31\textwidth} >{\raggedright\arraybackslash}p{0.38\textwidth}@{}}
    \toprule
    Feature & Unit square ($n = 4$)~\cite{heddon2026square} & Regular hexagon ($n = 6$, this paper) \\
    \midrule
    Planar cuts & $6$ ($4$ singletons, $2$ pairs) & $15$ ($6$ singletons, $6$ pairs, $3$ halves) \\
    Partial matchings / classes & $10$ involutions / $5$ histogram classes (sizes $1, 4, 2, 2, 1$) & $76$ involutions / $17$ histogram classes \\
    Fixed-$d$ regime count & Single supporting line ($d \ge 6$) & $5$ regimes across all $d \ge 2$ (\cref{thm:phases}) \\
    Late phase transition & None & Unique switch $122 \to 123$ at $d^* \in (\valDStarLoEight, \valDStarHiEight)$ (\cref{thm:real-crossing,cor:dstar-precise}) \\
    Finite attainment of $F(d)$ & Never for $d \ge 6$ ($\sqrt{2}$ descent) & If and only if $d = 2$ ($\sqrt{3}$ cubic descent, \cref{thm:attainers}) \\
    Triangle-only relaxation & Sufficient & Strictly fails at $d = 4$; $10{,}674$-ray cone needed (\cref{thm:relaxation-gap}) \\
    Fixed-$m$ leading ceiling & $1$ (attained at $m = 3$) & $3\sqrt{3} - 2 \approx \valJointZero$ (attained at $m = 9$) \\
    All-$m$ leading coefficient & $\sqrt{2}$ & $2 + \sqrt{3} \approx \valJointSat$ (\cref{thm:asymptotics}) \\
    Joint saturation exponent & $\alpha_c = 1/2$ ($m \asymp \sqrt{d}$) & $\alpha_c = 1$ ($m \asymp d$, \cref{thm:joint-bounds}) \\
    Equal-wire vs.\ array law & Coincide & Strict equal-wire plateau $2\sqrt{3}$ on $[1/3, 2/3]$ (\cref{cor:equal-wire-gap}) \\
    Budgeted / exact rate & Exact length: $36 d / m^2$ ($m \ge 6\sqrt{d}$) & Budgeted: $O(d^{2/3}/m^2)$; exact: $\Theta(d^2/m^2)$, $O(d/m^2)$ false (\cref{thm:budgeted-rate,thm:exact-lower}) \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Overview of the four pillars}

\begin{enumerate}[label=\textup{(\Roman*)},leftmargin=2.2em,itemsep=2pt]
  \item \emph{Oriented intersection-rank cone, five fixed-$d$ regimes, and the $122 \to 123$ switch (\cref{sec:cone,sec:phases}):} We prove that oriented cut-intersection inequalities are strictly necessary at $d = 4$ (\cref{thm:relaxation-gap}), establish the closed formula $F(d)$ across all $d \ge 2$ and every field $K$ (\cref{thm:supremum}), classify the ordered rank profiles of all positive-weight maximizers across the five regimes (\cref{thm:phases}), isolate the unique continuous crossing $d^* \in (\valDStarLoEight,\allowbreak \valDStarHiEight)$ (refined to $20$ decimals in \cref{cor:dstar-precise}; \cref{thm:switch,thm:real-crossing}), and determine the exact rotational non-uniqueness locus (\cref{prop:rotations}).
  \item \emph{Attainment dichotomy and large-$d$ asymptotics (\cref{sec:attainment}):} Finite attainment holds if and only if $d = 2$ with equal-multiplicity key rank profiles (\cref{thm:attainers}), while $F(d) - (2+\sqrt{3})\log d \to C_{\mathrm{hex}} \approx \valAsympConst$ and the tilted $\{S,B,K\}$ masses converge to $(\rho, \sigma, \rho)$ (\cref{thm:asymptotics,prop:weights-limit}).
  \item \emph{Joint $(m, d)$ scaling laws, equal-wire plateau, and fixed-length optima (\cref{sec:scaling}):} We prove non-asymptotic two-sided bounds for $c(\alpha)$ with additive error $3\log 720$ and exact endpoint equivalence at $m \ge 9$ (\cref{thm:joint-bounds,thm:joint-endpoint,cor:joint-law,cor:joint-adjusted}), separate the four-piece equal-wire curve $c_{\mathrm{eq}}(\alpha)$ on $(1/3, 1)$ (\cref{thm:equal-wire,cor:equal-wire-gap}), and determine the complete fixed-length leading tables $W_m$ and $C_m$ (\cref{thm:fixed-models,thm:array-leading,thm:weighted-leading,thm:fixed-bounds}).
  \item \emph{Budgeted vs.\ prescribed-length approximation rates (\cref{sec:rates}):} We establish the $62208\, d^{2/3}/m^2$ budgeted bound for $m \ge 120 d$ (\cref{thm:budgeted-rate}), the $357696\, d^2/m^2$ exact-length upper bound for $m \ge 36$ (\cref{thm:exact-upper}), and the $d^2/(10^{12} m^2)$ exact-length lower bound along infinitely many $m$ for $d \ge 10^6$ (\cref{thm:exact-lower}), ruling out any uniform $O(d/m^2)$ exact-length rate (\cref{cor:no-uniform-rate}).
\end{enumerate}

\section{Oriented Intersection-Rank Cone, Classes, and the Relaxation Gap}\label{sec:cone}

\subsection{Tilted KKT geometry and the 17 histogram classes}

For any nonempty list $L = (A_1, \dots, A_m)$ of $d$-valid arrays, tilting assigns summand $i$ the normalized probability weight and rescaled rank vector
\begin{equation}\label{eq:tilting}
  q_i := \frac{b(A_i)}{\sum_{j=1}^m b(A_j)}, \qquad
  u_k(A_i) := \frac{r_k(A_i)}{b(A_i)} \qquad (k \in \mathrm{Fin}\,15).
\end{equation}
Since $\sum_{k=0}^{14} w_k = 3$, substituting $r_k(A_i) = b(A_i)\, u_k(A_i)$ into~\eqref{eq:excess} yields the strictly concave log-linear optimization objective
\begin{equation}\label{eq:concave-score}
  E(L) = \Phi\!\left(\sum_{i=1}^m q_i\, u(A_i)\right), \qquad
  \Phi(y) := \sum_{k=0}^{14} w_k \log y_k.
\end{equation}
On the convex hull of normalized rank vectors $\{u(A)\}$, a probability distribution $q$ with positive mean vector $y = \sum_i q_i u(A_i)$ maximizes $\Phi$ if and only if the KKT supporting-hyperplane inequality
\begin{equation}\label{eq:kkt}
  \mathcal{T}_y(v) := \sum_{k=0}^{14} \frac{w_k\, v_k}{y_k} \le 3
\end{equation}
holds for every admissible competitor vector $v$, with equality on every positive-mass summand (\LeanSym{KKT.Certificate.optimal}, \LeanSym{KKT.optimal\_iff}). Because the regular hexagon is dihedrally symmetric, averaging any symmetric mean vector collapses $y \in \R_{>0}^{15}$ to a triple $(y_s, y_p, y_h) \in \R_{>0}^3$ repeated on the six singleton, six adjacent-pair, and three opposite-triple cuts, reducing the objective to
\begin{equation}\label{eq:three-coord-obj}
  \Phi_{\mathrm{sym}}(y_s, y_p, y_h) = 3\bigl(\rho \log y_s + \sigma \log y_p + \rho \log y_h\bigr),
\end{equation}
and collapsing the KKT test against a symmetric normal to $\frac{1}{3}\mathcal{T}_y(v) = \rho \frac{\bar{v}_s}{y_s} + \sigma \frac{\bar{v}_p}{y_p} + \rho \frac{\bar{v}_h}{y_h} \le 1$, where $(\bar{v}_s, \bar{v}_p, \bar{v}_h)$ are the group means of $v$.

Grouping the $76$ partial matchings by their crossing-count histograms across the three cut families yields exactly $17$ distinct classes (\cite{heddon2026hexagon}; \LeanSym{Profiles.table}). Only four classes ever carry positive mass in the fixed-$d$ optimum: single side $S$, non-adjacent two-side $B$, alternating three-side $F$, and key $K$. For the joint scaling constructions in \cref{sec:scaling}, we also use the parallel two-side matching $H = (01, 34)$ and the variable-opposite-bond key $K(u)$ ($0 \le u \le 1$) placing integer bond widths $(d, n, d)$ with $n = \lfloor d^u \rfloor \in \{1, \dots, d\}$ on the three edges $(01, 25, 34)$ of $\key{0}$ (interpolating from $H = K(0)$ at $n = 1$ to $K = K(1)$ at $n = d$, with realized exponent $\log n / \log d$ and exact normalized price $2 + 2\log n / \log d = 2 + 2u + O(1/\log d)$, \LeanSym{Scaling.\allowbreak bridge\_\allowbreak price}). \cref{tab:active-classes} records their exact coordinates.

\begin{table}[t]
  \centering
  \caption{The four active fixed-$d$ matching classes ($S, B, F, K$) together with the parallel pair $H$ and variable-bond key $K(u)$ (target exponent $u \in [0, 1]$, realized integer bond width $n = \lfloor d^u \rfloor$) used in the joint scaling constructions. Each class row in normalized space is the displayed raw group mean divided by its spectral bill $e^{P/3}$.}
  \label{tab:active-classes}
  \footnotesize
  \setlength{\tabcolsep}{5pt}
  \begin{tabular}{@{}l l c c c c c@{}}
    \toprule
    Class & Representative & Orbit size & Price $P/\log d$ & Raw singleton mean & Raw pair mean & Raw half mean \\
    \midrule
    $S$ & $(45)$ & $6$ & $1$ & $(d+2)/3$ & $(d+2)/3$ & $(d+2)/3$ \\
    $B$ & $(23, 45)$ & $6$ & $2$ & $(2d+1)/3$ & $(d^2+2d+3)/6$ & $(2d+1)/3$ \\
    $F$ & $(01, 23, 45)$ & $2$ & $3$ & $d$ & $(d^2+1)/2$ & $d$ \\
    $K$ & $(01, 25, 34)$ & $3$ & $4$ & $d$ & $(2d^2+1)/3$ & $(d^3+2d)/3$ \\
    \midrule
    $H$ & $(01, 34)$ & $3$ & $2$ & $(2d+1)/3$ & $(2d+1)/3$ & $(d^2+2)/3$ \\
    $K(u)$ & $(01, 25, 34)$ & $3$ & $2 + 2\log n/\log d$ & $(2d + n)/3$ & $(2dn + 1)/3$ & $(d^2 n + 2n)/3$ \\
    \bottomrule
  \end{tabular}
  \par\smallskip
  {\scriptsize Note: In the last row, $u \in [0, 1]$ is the target exponent and $n = \lfloor d^u \rfloor \in \{1, \dots, d\}$ is the integer bond width on the opposite diameter edge $(25)$, with realized exponent $\log n / \log d \in [0, 1]$ and exact normalized price $P/\log d = 2 + 2\log n / \log d = 2 + 2u + O(1/\log d)$ ($n = 1$ recovers $H$ and $n = d$ recovers $K$).}
\end{table}

\subsection{Oriented intersection-rank cone and the \texorpdfstring{$d = 4$}{d = 4} relaxation gap}

To extend the upper bound from the $76$ wire matchings to \emph{arbitrary} nonzero six-party arrays over any field $K$, we work in normalized log-rank coordinates $x_k(A) := \log r_k(A) / \log d \in [0, 3]$ ($k \in \mathrm{Fin}\,15$). Over every field $K$, choosing column bases of the $B \mid B^c$ and $C \mid C^c$ flattenings yields the elementary \emph{oriented intersection-rank inequality}
\begin{equation}\label{eq:rank-inter}
  r_{B \cap C}(A) \le r_B(A)\, r_C(A)
  \qquad (\text{\LeanSym{Tensors.rank\_inter}}),
\end{equation}
alongside complement symmetry $r_{S^c}(A) = r_S(A)$ and the local dimension cap $r_{\{i\}}(A) \le d$. Encoding each contiguous cut $C_k$ by its two boundary gaps between adjacent sites around the $6$-cycle turns the three-gap instances of~\eqref{eq:rank-inter} into the $60$ classical triangle inequalities of a six-point semimetric, capped by $x_{\{i\}} \le 1$. Crucially, however, \eqref{eq:rank-inter} also supplies six \emph{overlapping-pair intersection inequalities}
\begin{equation}\label{eq:overlap-ineq}
  x_{\{i\}} \le x_{\{i-1,i\}} + x_{\{i,i+1\}}
  \qquad (i \in \Z/6\Z),
\end{equation}
from $\{i\} = \{i-1,i\} \cap \{i,i+1\}$, together with $54$ further four-point inequalities such as $x_{\{0\}} \le x_{\{0,1\}} + x_{\{1,2\}}$ (from $\{0\} = \{0,1\} \cap \{1,2\}^c$), which neither the metric inequalities nor~\eqref{eq:overlap-ineq} implies. Let $\mathcal{P}_{\mathrm{metric}} \subset \R^{15}$ denote the \emph{triangle-only relaxation} (\LeanSym{MetricProfile}: the $66$ walls consisting of the $60$ six-point triangle inequalities and the $6$ singleton caps $x_{\{i\}} \le 1$, which imply nonnegativity), and let $\mathcal{P}_{\mathrm{real}} \subset \R^{15}$ denote the full \emph{oriented intersection-rank relaxation} (\LeanSym{RealProfile}, \texttt{Tensors/Distances.lean}): nonnegativity ($15$ walls), singleton caps ($6$ walls), and every oriented intersection-rank inequality $x_F \le x_{F'} + x_{F''}$ with $F = F' \cap F''$ where $F, F', F''$ are planar cuts or their complements, identifying $x_{C_k^c} = x_{C_k}$ ($120$ walls: $60$ metric triangle inequalities, the $6$ overlapping-pair inequalities~\eqref{eq:overlap-ineq}, and $54$ further four-point inequalities, for $141$ walls total).

A naive metric relaxation is provably insufficient to recover $F(d)$ for arbitrary arrays.

\begin{theorem}[Strict relaxation gap of the triangle-only cone at $d = 4$, \LeanSym{Tensors.metric\_gap}]\label{thm:relaxation-gap}
At local dimension $d = 4$, the supremum of the concave objective $\Phi$ over the convex hull of normalized rank profiles in the triangle-only relaxation $\mathcal{P}_{\mathrm{metric}}$ is strictly greater than $F(4)$: there exists a real convex combination in the hull of $\mathcal{P}_{\mathrm{metric}}$ with objective value strictly exceeding $F(4)$.
\end{theorem}

\begin{proof}[Proof outline]
Consider the explicit integer exponent vector $v_{\mathrm{bad}} \in \R^{15}$ (\LeanSym{Tensors.bad}) with $x_k = 1$ on all six singletons and all three opposite triples, and adjacent-pair exponents $(2, 0, 2, 0, 0, 0)$ (\LeanSym{Tensors.separated}). Direct verification checks all $66$ triangle-plus-cap inequalities, so $v_{\mathrm{bad}} \in \mathcal{P}_{\mathrm{metric}}$. Yet at both site~$4$ (incident pairs $\{3,4\}, \{4,5\}$) and site~$5$ (incident pairs $\{4,5\}, \{5,0\}$), both incident adjacent pairs have exponent $0$ while the singleton exponent equals $1$, violating~\eqref{eq:overlap-ineq} (checked at site~$4$ in \LeanSym{Tensors.separated}), so $v_{\mathrm{bad}} \notin \mathcal{P}_{\mathrm{real}}$. Its planar price is $6 - 2\sqrt{3}$, giving $4^{(6-2\sqrt{3})/3} < 13/4$, while against the certified $d = 4$ optimal normal $\nabla \Phi(y(4))$ its KKT test satisfies $\mathcal{T}_{y(4)}(u(v_{\mathrm{bad}})) > 3$ (\LeanSym{Tensors.improving}). By the KKT converse (\LeanSym{KKT.optimal\_iff}), mixing a small positive weight of $v_{\mathrm{bad}}$ into the $d = 4$ optimizer strictly increases $\Phi$ above $F(4)$.
\end{proof}

To certify the KKT bound $\mathcal{T}_{y(d)}(u(x)) \le 3$ over $\mathcal{P}_{\mathrm{real}}$ for every $d \ge 2$, the Lean library first runs a kernel-verified cone-coverage checker (\LeanSym{Cone.Cover}) over the $66$ metric-plus-cap walls, producing an exact generating set of $10{,}674$ vertices (\texttt{Stage66.lean}, proved as a coverage theorem without requiring irredundancy). Among these $10{,}674$ generators, $1{,}579$ vertices violate at least one overlapping-pair inequality~\eqref{eq:overlap-ineq}; all but $7$ already satisfy $\mathcal{T}_{y(d)} \le 3$ directly, while \texttt{Tensors/Chords.lean} handles the $7$ remaining exceptional vertices (\LeanSym{Tensors.exceptions}) specially: at each exceptional vertex $b$, one singleton exponent equals $1$ while both incident adjacent pairs equal $0$, so the affine functional $g(x) := x_{\{i\}} - x_{\{i-1,i\}} - x_{\{i,i+1\}}$ equals $+1$ at $b$, is bounded below by $-3$ on the $66$-wall polytope, and satisfies $g(x) \le 0$ on $\mathcal{P}_{\mathrm{real}}$. Subtracting $L(b)\, g$ from any supporting tangent minorant $L$ reduces the bound at $b$ to testing the ordinary vertices and quarter-chord points $(3b + v)/4$ (\LeanSym{Tensors.Support}, \LeanSym{Tensors.Rearrange}). Across all $10{,}674$ generators and these chord points, dimension-band arithmetic (\texttt{Bounds/Windows.lean}, \texttt{Bounds/Powers.lean}) certifies the universal KKT bound (\LeanSym{Tensors.universal\_test}) and exact contact rigidity (\LeanSym{Tensors.contact\_iff}): equality $\mathcal{T}_{y(d)}(u(x)) = 3$ holds on $\mathcal{P}_{\mathrm{real}}$ if and only if $x$ is the exact integer crossing profile $c_X$ of an active matching $X$ at dimension $d$. Notably, this fixed-$d$ KKT and contact certification uses only the $66 + 6$ wall subset (metric-plus-cap walls together with~\eqref{eq:overlap-ineq}), whereas the fixed-length frontier certificates in \cref{sec:fixed-frontier} (\LeanSym{Frontier.Support}) use the full $141$-wall $\mathcal{P}_{\mathrm{real}}$ set.

\section{Fixed-Dimension Phase Classification and the \texorpdfstring{$122 \to 123$}{122 to 123} Switch}\label{sec:phases}

\subsection{Closed formula and five-regime classification across all \texorpdfstring{$d \ge 2$}{d >= 2}}

Define the active class list $\mathcal{P}(d)$ (\LeanSym{phase}) across all integers $d \ge 2$ by
\begin{equation}\label{eq:phase-def}
  \mathcal{P}(d) :=
  \begin{cases}
    \{K\}, & d = 2,\\
    \{F, K\}, & d = 3,\\
    \{B, F, K\}, & d = 4,\\
    \{B, K\}, & 5 \le d \le 122,\\
    \{S, B, K\}, & d \ge 123.
  \end{cases}
\end{equation}
On each regime, the optimal tilted class-mass triple $q(d) = \LeanSym{closedWeights}(d)$ admits an explicit closed formula without any variational choice (\LeanSym{ClosedForm.lean}):
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Singleton ($d = 2$):} $q_K(2) = 1$ and $y(2) = u_K(2)$, where $u_C(d)$ denotes the normalized group-mean row of class $C$ from \cref{tab:active-classes}.
  \item \emph{Edges ($d = 3$ with $A = F$, and $5 \le d \le 122$ with $A = B$):} Writing $y(u) = u\, u_A(d) + (1-u)\, u_K(d)$ and defining the cleared KKT numerator $N(v) := \sum_{j=1}^3 W_j (u_{A,j} - u_{K,j})\prod_{i \neq j} v_i$, put $\ell := N(u_K) > 0$, $n := N(u_A) < 0$, and $b := N(u_A + u_K) - \ell - n$. The unique interior optimum has odds and mass
  \begin{equation}\label{eq:edge-closed}
    z = \frac{b + \sqrt{b^2 - 4 n \ell}}{-2n} > 0, \qquad
    u = \frac{z}{1 + z} \in (0, 1).
  \end{equation}
  \item \emph{Triangles ($d = 4$ with $(B, F, K)$, and $d \ge 123$ with $(S, B, K)$):} Let $V \in \R^{3 \times 3}$ have the three active normalized rows in the displayed order. Solve $V\lambda = \mathbf{1}$, set $y_j = W_j / \lambda_j$, and recover the strictly positive tilted class masses from $V^{\mathsf{T}} q = y$.
\end{itemize}
Set $F_{\mathrm{closed}}(d) := 3(\rho \log y_s(d) + \sigma \log y_p(d) + \rho \log y_h(d))$, where $y(d) = \sum_{C \in \mathcal{P}(d)} q_C(d)\, u_C(d)$.

\begin{theorem}[Exact fixed-$d$ spectral supremum over every field, \LeanSym{planar\_spectral\_supremum}]\label{thm:supremum}
For every field $K$ and every integer $d \ge 2$, the closed-form value $F_{\mathrm{closed}}(d)$ equals:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item the attained maximum of $\Phi$ on the real convex hull of the $76$ wire profiles, on the real convex hull of all $d$-valid six-party array profiles over $K$, and on the convex hull of the oriented intersection-rank relaxation $\mathcal{P}_{\mathrm{real}}$;
  \item the exact least upper bound $F(d)$ over all nonempty finite lists of equal-wire matching arrays over $K$ and over all nonempty finite lists of arbitrary $d$-valid six-party arrays over $K$.
\end{enumerate}
Moreover, $F_{\mathrm{closed}}(d)$ is attained by a finite list of $d$-valid arrays (or wire arrays) over $K$ if and only if $d = 2$.
\end{theorem}

\begin{theorem}[Complete five-regime rank-profile classification, \LeanSym{complete\_phases}]\label{thm:phases}
Let $K$ be any field, let $d \ge 2$ be an integer, and let $(A_i)_{i \in I}$ be a finite family of $d$-valid six-party arrays over $K$ with probability weights $(p_i)_{i \in I}$ achieving $\Phi(\sum_{i \in I} p_i\, u(A_i)) = F(d)$. Then there exists a matching assignment $X : I \to \mathrm{allMatchings}$ such that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item for every $i \in I$ with $p_i > 0$, the class of $X(i)$ lies in $\mathcal{P}(d)$ and the ordered planar flattening ranks of $A_i$ satisfy $r_k(A_i) = d^{c_{X(i)}(k)}$ for every $k \in \mathrm{Fin}\,15$;
  \item the total probability mass placed on each class equals the unique closed vector $q(d)$ given by \LeanSym{closedWeights};
  \item a class carries strictly positive total mass if and only if it belongs to $\mathcal{P}(d)$.
\end{enumerate}
\end{theorem}

\begin{remark}[Rank-profile scope]\label{rem:rank-profile-scope}
\cref{thm:phases} (and \cref{thm:attainers} below) classifies the \emph{ordered $15$-cut flattening rank profiles} and class probability totals of positive-weight summands in any maximizing distribution over an arbitrary field $K$. It does \emph{not} assert that the raw tensor entries of an optimizing array must coincide with wire tensors up to local basis change; any $d$-valid array over $K$ realizing the same ordered $15$-cut rank profile achieves the same objective value.
\end{remark}

\begin{table}[t]
  \centering
  \caption{Exact five-regime phase table, closed-form supremum $F(d)$ (in nats), active tilted class masses $(q_S, q_B, q_F, q_K)$, and restricted $\{B,K\}$ directional residual $r_S(d)$ at selected dimensions $d \ge 2$, computed at $80$-digit precision. At $d = 2$, $F(2)$ agrees exactly with the $m = 3$ key-triple formula of~\cite{heddon2026hexagon} (Theorem~4.1, Eqs.~(4.2)--(4.3)).}
  \label{tab:phases}
  \footnotesize
  \setlength{\tabcolsep}{5pt}
  \PaperTablePhases
\end{table}

\subsection{The \texorpdfstring{$122 \to 123$}{122 to 123} switch, unique continuous crossing \texorpdfstring{$d^*$}{d*}, and permanent tail stability}

For any real dimension $x \ge 5$, let $y_{\mathrm{BK}}(x)$ denote the unique maximizer of $\Phi_{\mathrm{sym}}$ on the closed line segment joining the continuously interpolated normalized rows $u_B(x)$ and $u_K(x)$, given by~\eqref{eq:edge-closed} (\LeanSym{real\_bk\_maximum}). The \emph{restricted $S$-directional residual} is
\begin{equation}\label{eq:rS-def}
  r_S(x) := 3\left(\sum_{j=1}^3 \frac{W_j\, u_{S,j}(x)}{y_{\mathrm{BK},j}(x)} - 1\right).
\end{equation}
By the KKT condition~\eqref{eq:kkt}, adding class $S$ to the $\{B,K\}$ optimum strictly improves the objective if and only if $r_S(x) > 0$.

\begin{theorem}[Sharp integer switch between $122$ and $123$, \LeanSym{switch\_iff}]\label{thm:switch}
For every integer $d \ge 5$ and every maximizer $u \in [0, 1]$ on the $\{B,K\}$ segment at dimension $d$,
\[
  r_S(d) < 0 \iff d \le 122, \qquad\text{and}\qquad
  r_S(d) > 0 \iff d \ge 123.
\]
\end{theorem}

\begin{theorem}[Unique continuous real crossing on $[5, \infty)$, \LeanSym{real\_switch\_iff}]\label{thm:real-crossing}
The continuous function $r_S : [5, \infty) \to \R$ agrees with the discrete residual at every integer $d \ge 5$ and admits a unique zero $d^* \in [5, \infty)$ (\LeanSym{unique\_real\_crossing}). For every real $x \ge 5$,
\[
  r_S(x) < 0 \iff x < d^*, \qquad
  r_S(x) = 0 \iff x = d^*, \qquad
  r_S(x) > 0 \iff x > d^*.
\]
\end{theorem}

\begin{corollary}[Twenty-decimal certified enclosure of $d^*$, \LeanSym{dStar\_precise}]\label{cor:dstar-precise}
The unique real crossing $d^*$ satisfies the certified strict enclosure
\[
  \valDStarLo < d^* < \valDStarHi.
\]
\end{corollary}

In addition, exact dyadic-decimal interval arithmetic in the Lean kernel (\LeanSym{Precision.\allowbreak digits122}, \LeanSym{Precision.\allowbreak digits123}) certifies width-$10^{-80}$ rational enclosures for the discrete switch residuals at $d = 122$ and $d = 123$:
{\footnotesize
\begin{align}
  -576313827637501463806634704605585957690526150210758626069638960188178350378160 &\nonumber\\
  < 10^{80}\, r_S(122) <{}
  -576313827637501463806634704605585957690526150210758626069638960188178350378159,& \label{eq:res122}\\
  +33060960807621346791109402013743303621350175398129529767150270073950238331392 &\nonumber\\
  < 10^{80}\, r_S(123) <{}
  +33060960807621346791109402013743303621350175398129529767150270073950238331393,& \label{eq:res123}
\end{align}}
yielding $r_S(122) \approx \valResOneTwoTwo$ and $r_S(123) \approx +\valResOneTwoThree$ (note that this intrinsic fixed-$d$ phase transition is unrelated to the $m = 2$ orbit crossover between $d = 7$ and $d = 8$ in~\cite{heddon2026hexagon}).

\begin{proof}[Proof outline for \cref{thm:switch,thm:real-crossing,cor:dstar-precise}]
Existence of a real zero in $(122, 123)$ follows immediately from continuity of $r_S$ on $[5, \infty)$ (\LeanSym{real\_\allowbreak residual\_\allowbreak continuous}) and the certified sign change~\eqref{eq:res122}--\eqref{eq:res123}. To prove global uniqueness without a numerical root finder, put $t := x^{1/3} > 1$. At any zero $r_S(x) = 0$, the gradient $\nabla \Phi_{\mathrm{sym}}(y)$ takes value $3$ on all three active rows $S, B, K$ (matching~\eqref{eq:three-coord-obj}), so the normalized supporting normal $n := \nabla \Phi_{\mathrm{sym}}(y)/3$ takes value $1$ on $S, B, K$ (\texttt{Geometry.lean}) and is proportional to $(u_B - u_S) \times (u_K - u_S)$, while $y$ lies in the plane spanned by $u_B$ and $u_K$ (\LeanSym{Crossing.\allowbreak Eliminate}). Clearing positive factors yields a necessary degree-$21$ polynomial equation $P(\sigma, t) = 0$. Setting $z := t - 1 > 0$, the shifted polynomial $P(\sigma, z + 1)$ has exactly seventeen strictly negative coefficients (degrees $0$ through $16$) followed by five strictly positive coefficients (degrees $17$ through $21$), so
\[
  \frac{P(\sigma, z + 1)}{z^{16}} = z\, H(z) - L(1/z)
\]
where $H$ (degree $4$) and $L$ (degree $16$) have strictly positive coefficients (\LeanSym{Crossing.Isolate}). Hence $z \mapsto P(\sigma, z+1)/z^{16}$ is strictly increasing on $(0, \infty)$, guaranteeing at most one root $t > 1$; rational endpoint checks on $P(\sigma, t)$ then enclose $d^* = t^3$ to $10^{-20}$.

To prove that no further phase transition ever occurs for $d \ge 123$ (\LeanSym{stable\_tail}), compactify $d$ via $x := d^{-1/3} \in (0, 123^{-1/3}]$ and rescale the three columns of the $\{S,B,K\}$ matrix by $(3x^2, 6x^4, 3x^5)$ (\LeanSym{TailChart.lean}). In this chart, the rescaled $\{S,B,K\}$ matrix has polynomial entries in $x$ and converges to the $3 \times 3$ identity matrix as $x \to 0$. Thirteen explicit rational intervals cover $[0, 123^{-1/3}]$, certifying strict positivity of all three tilted masses $(q_S, q_B, q_K)$ and uniform upper bounds $< 1$ on the KKT tests of all $14$ remaining classes (\LeanSym{Tail.lean}).
\end{proof}

\begin{figure}[t]
  \centering
  \HexagonFigPhaseCrossing
  \caption{Left~(a): Continuous restricted $\{B,K\}$ directional residual $r_S(x)$ on $x \in [5, 220]$, reaching about $-0.70$ near $x \approx 20$ before crossing zero uniquely at $d^* \in (\valDStarLoEight, \valDStarHiEight)$ between $d = 122$ ($r_S \approx \valRSOneTwoTwoSix$) and $d = 123$ ($r_S \approx +\valRSOneTwoThreeSix$). Right~(b): Exact optimal tilted class masses $(q_S, q_B, q_F, q_K)$ across all five fixed-$d$ regimes on a logarithmic dimension scale from $d = 2$ to $d = 10^6$, converging to the asymptotic limit $(\rho, \sigma, \rho) \approx (\valRho, \valSig, \valRho)$ (\cref{prop:weights-limit}).}
  \label{fig:phase-crossing}
\end{figure}

\subsection{Rotational multiplicity intervals on the 76-matching simplex}

While the total tilted mass of each class is uniquely determined for every $d \ge 2$ (\cref{thm:phases}(ii)), individual rotation probabilities inside the active classes need not be unique on the two three-class faces ($d = 4$ and $d \ge 123$). Starting from the rotation-invariant uniform distribution within each active class, let $a, b, f \in \R$ be alternating site-parity amplitudes added to the untilted variables $q_i / d^{P_i/3}$ on classes $S, B, F$ respectively (reversing sign upon shifting by one vertex, with $K$ weights fixed). Preservation of all $15$ cut means holds if and only if inactive amplitudes vanish, all probabilities remain nonnegative, and
\begin{equation}\label{eq:rotation-eq}
  2a + (d + 3)b + (d + 1)f = 0
  \qquad (\text{\LeanSym{Rotations.optimizer\_iff}}).
\end{equation}

\begin{proposition}[Rotational uniqueness dichotomy, \LeanSym{Rotations.unique\_iff}]\label{prop:rotations}
For every integer $d \ge 2$, the maximizing probability distribution on the $76$-matching simplex is unique if and only if $d \in \{2, 3\} \cup \{5, \dots, 122\}$. At $d = 4$ and for every $d \ge 123$, equation~\eqref{eq:rotation-eq} produces a nontrivial one-parameter interval of maximizing distributions containing the rotation-invariant optimizer in its relative interior (\LeanSym{Rotations.local\_interval}).
\end{proposition}

\section{Finite Attainment Dichotomy and Large-Dimension Asymptotics}\label{sec:attainment}

On the unit square, Theorem~B(ii) of~\cite{heddon2026square} ruled out finite attainment of $F(d)$ for all $d \ge 6$ using a $\sqrt{2}$ descent. On the regular hexagon, the full range $d \ge 2$ exhibits a sharp transition at the very bottom dimension $d = 2$: finite attainment succeeds at $d = 2$ and fails for every $d \ge 3$ over every field $K$.

\begin{theorem}[Exact finite-attainment classification over every field, \LeanSym{tensor\_attainers}]\label{thm:attainers}
Let $K$ be any field, let $d \ge 2$ be an integer, and let $L = (A_1, \dots, A_m)$ be a nonempty finite list of $d$-valid six-party arrays over $K$. Then $E(L) = F(d)$ holds if and only if:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item $d = 2$; and
  \item there exists a matching assignment $X : \{1, \dots, m\} \to \{\key{0}, \key{1}, \key{2}\}$ using the three key matchings in equal multiplicities (so $3 \mid m$ and each $\key{j}$ occurs $m/3$ times) such that $r_k(A_i) = 2^{c_{X(i)}(k)}$ for every $i \in \{1, \dots, m\}$ and every $k \in \mathrm{Fin}\,15$.
\end{enumerate}
\end{theorem}

\begin{remark}[Relation to Theorem~4.1 of~\cite{heddon2026hexagon}]\label{rem:paper3-d2}
Theorem~4.1 and Eqs.~(4.2)--(4.3) of~\cite{heddon2026hexagon} proved that among all $76{,}076$ equal-wire triples ($m = 3$), $\{\key{0}, \key{1}, \key{2}\}$ uniquely maximizes $E_3$ for every $d \ge 2$, with closed value $E_3(\{\key{0}, \key{1}, \key{2}\}, 2) \approx \valFTwo$. \cref{thm:supremum,thm:attainers} establish that at $d = 2$ this exact value is the unrestricted supremum over \emph{all} lengths $m \ge 1$ and \emph{all} $2$-valid arrays over every field $K$, that equal-multiplicity key rank profiles are the sole finite attainers, and that finite attainment fails for every $d \ge 3$ (\LeanSym{never\_attained}).
\end{remark}

\begin{proof}[Proof outline for \cref{thm:attainers}]
At $d = 2$, $y(2) = u_K(2)$ is realized directly by the balanced three-key list, and uniqueness of the rank profile and rotational multiplicity forces equal multiplicities of $\{\key{0}, \key{1}, \key{2}\}$ (\LeanSym{finite\_optimizers}). For $d \ge 3$, suppose a finite list $L$ attains $F(d)$. Clearing the common bill $w = \sum_i b(A_i) > 0$, the three optimal group means $(y_s, y_p, y_h) = (a/w, b/w, c/w)$ must be \emph{commensurable} with a positive integer triple $(a, b, c) \in \N_{>0}^3$ (\LeanSym{Obstruction.lean}). At every $d \ge 3$, class $K$ and the active middle class $M \in \{F, B\}$ are both active (\cref{thm:phases}), so $\langle \nabla \Phi_{\mathrm{sym}}(y), u_t \rangle = 3$ (matching~\eqref{eq:three-coord-obj}); writing $n := \nabla \Phi_{\mathrm{sym}}(y)/3$ for the normalized supporting normal (\texttt{Geometry.lean}), the KKT contact equations $\langle n, u_t \rangle = 1$ ($t \in \{K, M\}$) clear denominators to
\[
  \bigl(O_t + \sqrt{3}\, Q_t\bigr) = \frac{6abc}{\rho w}\, d^{P_t/3}
  \qquad (t \in \{K, M\}),
\]
where $O_t, Q_t \in \N$ are explicit positive integers determined by $(d, a, b, c)$ and the polynomial row entries of $t$. Eliminating $6abc/(\rho w)$ gives $(O_K + \sqrt{3}\, Q_K) d^{P_M/3} = (O_M + \sqrt{3}\, Q_M) d^{P_K/3}$. Cubing both sides removes the fractional power $d^{1/3}$ completely (valid even when $d$ is a perfect cube!), yielding an identity in $\Z[\sqrt{3}]$. Applying the Galois conjugation $\sqrt{3} \mapsto -\sqrt{3}$ and injectivity of the real cube map (\LeanSym{Conjugation.lean}) forces the integer coefficient equality $Q_K d^{P_M/3} = Q_M d^{P_K/3}$, contradicting the strict adjacent-pair gap between $K$ and $M \in \{F, B\}$ for every $d \ge 3$.
\end{proof}

We next determine the exact large-$d$ asymptotic expansion of $F(d)$ and its limiting class masses.

\begin{theorem}[Large-dimension asymptotics, \LeanSym{spectral\_asymptotic}]\label{thm:asymptotics}
As $d \to \infty$,
\begin{equation}\label{eq:asymptotic}
  F(d) - (2 + \sqrt{3})\log d \longrightarrow C_{\mathrm{hex}}
  := 3\Bigl(2\rho \log\!\frac{\rho}{3} + \sigma \log\!\frac{\sigma}{6}\Bigr)
  \approx \valAsympConstTwelve.
\end{equation}
\end{theorem}

\begin{proposition}[Asymptotic class masses, \LeanSym{weights\_limit}]\label{prop:weights-limit}
As $d \to \infty$, the optimal tilted class-mass vector $(q_S(d), q_B(d), q_K(d))$ converges to $(\rho, \sigma, \rho) \approx (\valRho, \valSig, \valRho)$.
\end{proposition}

\begin{proof}[Proof outline for \cref{thm:asymptotics,prop:weights-limit}]
Using the compactified $\{S,B,K\}$ tail chart at $x = d^{-1/3} \to 0$ (\texttt{TailChart.lean}), the rescaled matrix tends continuously to $I_3$, so the plane vector $\lambda(x) \to (1, 1, 1)$, the rescaled optimum $v(x) = (v_s, v_p, v_h)$ tends to $(\rho, \sigma, \rho)$, and the tilted masses satisfy $(q_S, q_B, q_K) \to (\rho, \sigma, \rho)$. Undoing the column rescaling $(3x^2, 6x^4, 3x^5)$ multiplies the group means by $(d^{2/3}/3,\, d^{4/3}/6,\, d^{5/3}/3)$, whose weighted logarithm contributes
\[
  3\left(\rho\cdot\frac{2}{3} + \sigma\cdot\frac{4}{3} + \rho\cdot\frac{5}{3}\right)\log d
  = (7\rho + 4\sigma)\log d = (2 + \sqrt{3})\log d
\]
plus the continuous offset $3(\rho\log(v_s/3) + \sigma\log(v_p/6) + \rho\log(v_h/3)) \to C_{\mathrm{hex}}$.
\end{proof}

\cref{prop:weights-limit} explains both the inevitability of the $122 \to 123$ switch and the scaling threshold $\alpha_c = 1$ proved in \cref{sec:scaling}: because $q_S(d) \to \rho > 0$, class $S$ cannot remain inactive at large $d$, and because the spectral bills of $(S, B, K)$ are $(d^{1/3}, d^{2/3}, d^{4/3})$, the optimal \emph{untilted} multiplicities scale as
\[
  n_S : n_B : n_K \;\asymp\; \frac{\rho}{d^{1/3}} : \frac{\sigma}{d^{2/3}} : \frac{\rho}{d^{4/3}}
  \;=\; \rho\, d : \sigma\, d^{2/3} : \rho.
\]
Hence at least order $d$ summands ($\alpha = \log m / \log d \ge 1$) are required to represent all three asymptotic classes simultaneously, twice the unit-square threshold $\alpha_c = 1/2$ ($m \asymp \sqrt{d}$).

\section{Joint Scaling Laws, Equal-Wire Plateau, and Fixed-Length Frontier}\label{sec:scaling}

In this section we resolve Open Problems~1 and~2 of~\cite{heddon2026hexagon} (Sec.~7.3), bridging the fixed-multiplicity ceiling $3\sqrt{3} - 2 \approx \valJointZero$ of~\cite{heddon2026hexagon} (Theorem~5.1) to the unbounded-multiplicity coefficient $2 + \sqrt{3} \approx \valJointSat$ of \cref{thm:asymptotics}.

\subsection{Exact joint \texorpdfstring{$(m, d)$}{(m, d)} scaling law for arbitrary arrays}\label{sec:joint-scaling}

Define the three-piece continuous scaling function $c : \R_{\ge 0} \to \R$ (\LeanSym{jointCoefficient}) by
\begin{equation}\label{eq:joint-curve}
  c(\alpha) := 3\sqrt{3} - 2 + \frac{3\rho}{2}\bigl(\min(\alpha, 1/3) + \min(\alpha, 1)\bigr)
  = \begin{cases}
    3\sqrt{3} - 2 + 3\rho\,\alpha, & 0 \le \alpha \le 1/3,\\
    \tfrac{5}{2}\sqrt{3} - 1 + \tfrac{3}{2}\rho\,\alpha, & 1/3 \le \alpha \le 1,\\
    2 + \sqrt{3}, & \alpha \ge 1.
  \end{cases}
\end{equation}
The curve $c(\alpha)$ is continuous on $\R_{\ge 0}$, strictly increasing on $[0, 1]$ from $c(0) = 3\sqrt{3} - 2 \approx \valJointZero$ through $c(1/3) = 2\sqrt{3} \approx \valJointThird$ to $c(1) = 2 + \sqrt{3} \approx \valJointSat$, and saturates at $2 + \sqrt{3}$ if and only if $\alpha \ge \alpha_c = 1$ (\LeanSym{joint\_saturation\_iff}).

\begin{theorem}[Non-asymptotic joint scaling bounds over every field, \LeanSym{joint\_finite\_bounds}]\label{thm:joint-bounds}
For every field $K$, every integer $d \ge 2$, and every integer $m \ge 9$,
\begin{equation}\label{eq:joint-sandwich}
  c\!\left(\frac{\log m}{\log d}\right) - \frac{3\log 720}{\log d}
  \;\le\; \frac{F_{=}(m, d)}{\log d}
  \;\le\; \frac{F_{\le}(m, d)}{\log d}
  \;\le\; c\!\left(\frac{\log m}{\log d}\right).
\end{equation}
\end{theorem}

In fact, the upper bound $F_{\le}(m, d) \le c(\log m / \log d)\log d$ holds already for all $m \ge 1$ and $d \ge 2$ over every field $K$ (\LeanSym{joint\_upper\_bound}), and whenever $\lfloor d^\alpha \rfloor \ge 9$ the explicit floor-power witness satisfies $E(L) \ge c(\alpha)\log d - 3\log 1440$ (\LeanSym{joint\_power\_witness}).

The condition $m \ge 9$ in \cref{thm:joint-bounds} is not a technical artifact: at $\alpha = 0$, fixed budgets $m \le 8$ sit strictly below $c(0) = 3\sqrt{3} - 2$ (for instance $m = 1$ forces $E([A]) = 0$ identically, \LeanSym{one\_term\_values}). Let $C_m$ denote the exact fixed-length arbitrary-array coefficient determined in \cref{sec:fixed-frontier} (\cref{tab:fixed-frontier}, with $C_m = 3\sqrt{3} - 2$ for $m \ge 9$ and $C_8 < 3\sqrt{3} - 2$).

\begin{theorem}[Exact endpoint equivalence, \LeanSym{joint\_scaling\_iff}]\label{thm:joint-endpoint}
Let $K$ be any field, let $\alpha \ge 0$, and let $(m(d))_{d \ge 1}$ be a sequence of positive integers with $m(d) \ge 1$ eventually and $\log m(d)/\log d \to \alpha$ as $d \to \infty$. Then
\[
  \lim_{d \to \infty} \frac{F_{\le}(m(d), d)}{\log d} = c(\alpha)
  \iff m(d) \ge 9 \text{ eventually}.
\]
When $m(d) \ge 9$ eventually, the prescribed-length optimum $F_{=}(m(d), d)/\log d$ also converges to $c(\alpha)$ (\LeanSym{joint\_scaling\_sequence}).
\end{theorem}

\begin{corollary}[Power-law budgets, \LeanSym{joint\_scaling\_law}]\label{cor:joint-law}
For every field $K$ and every real $\alpha \ge 0$, setting $b(d) := \max(9, \lfloor d^\alpha \rfloor)$ gives
\[
  \lim_{d \to \infty} \frac{F_{\le}(b(d), d)}{\log d}
  = \lim_{d \to \infty} \frac{F_{=}(b(d), d)}{\log d}
  = c(\alpha).
\]
With $b_1(d) := \max(1, \lfloor d^\alpha \rfloor)$, both limits equal $c(\alpha)$ for $\alpha > 0$ and jump to $0$ at $\alpha = 0$ (\LeanSym{joint\_\allowbreak scaling\_\allowbreak floor}).
\end{corollary}

\begin{corollary}[Universal small-budget adjusted law, \LeanSym{joint\_scaling\_adjusted}]\label{cor:joint-adjusted}
For every field $K$, every $\alpha \ge 0$, and every sequence $(m(d))$ with $m(d) \ge 1$ eventually and $\log m(d)/\log d \to \alpha$,
\[
  \lim_{d \to \infty}\left(\frac{F_{\le}(m(d), d)}{\log d} - C_{m(d)}\right)
  = \lim_{d \to \infty}\left(\frac{F_{=}(m(d), d)}{\log d} - C_{m(d)}\right)
  = c(\alpha) - (3\sqrt{3} - 2),
\]
even when $m(d)$ oscillates among small budgets $\{1, \dots, 8\}$.
\end{corollary}

\begin{proof}[Proof architecture for \cref{thm:joint-bounds,thm:joint-endpoint}]
\emph{Upper bound} (\LeanSym{Scaling.Cone}, \LeanSym{Scaling.Upper}, \LeanSym{Scaling.\allowbreak Law.\allowbreak dual}).
Put $D := \log d$ and $M := \log m$. Evaluating the normalized price $p(x) = \sum_k w_k x_k$ at the two rational endpoints $17/10 < \sqrt{3} < 9/5$ across all $10{,}674$ generators of the cone cover (including the $7$ exceptional rays) proves that every $x \in \mathcal{P}_{\mathrm{real}}$ satisfies (\LeanSym{RealProfile.\allowbreak price\_\allowbreak bounds})
\begin{equation}\label{eq:price-bounds}
  x_k \le p(x) \quad (\forall k \in \mathrm{Fin}\,15), \qquad
  2 x_h \le p(x) + 2 \quad (\text{every opposite-triple cut } h),
\end{equation}
together with the coordinate caps $x_s \le 1$, $x_p \le 2$, $x_h \le 3$. For any nonempty list $L$ of at most $m$ valid arrays, let $T := \log\sum_{A \in L} e^{P(A)/3}$. Every per-row bound $\log r_k(A) \le z + P(A)/3$ survives summation as $\log\sum_{A \in L} r_k(A) \le z + T$, while singletons also obey the inventory cap $\sum_{A \in L} r_s(A) \le m d$. Combining $P(A) \le 3T$ with~\eqref{eq:price-bounds} yields the six group bounds on $s, p', h$ (upper bounds on $\log\sum r_k - T$ for singletons, pairs, and halves):
\begin{equation}\label{eq:six-dual}
  s \le \min(D + M - T,\, 2D/3), \qquad
  p' \le \min(2T,\, 4D/3), \qquad
  h \le \min(D + T/2,\, 5D/3).
\end{equation}
Eliminating the free variable $T$ in $3(\rho s + \sigma p' + \rho h)$ splits into three exact regimes:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item $M \le D/3$: combine $s + h \le 2D + M - T/2$ with $\frac{\rho}{4} p' \le \frac{\rho}{2} T$ and $(\sigma - \frac{\rho}{4}) p' \le (\sigma - \frac{\rho}{4}) \frac{4D}{3}$ (valid since $\sigma > \rho/4$);
  \item $D/3 \le M \le D$: average the two singleton bounds to get $s \le \frac{1}{2}(D + M - T) + \frac{1}{3}D$, cancelling $T/2$ against $h \le D + T/2$, with $p' \le 4D/3$;
  \item $M \ge D$: use the three absolute caps $(2D/3, 4D/3, 5D/3)$.
\end{itemize}
In all three regimes, $E(L) \le D\, c(M/D)$ with zero additive slack.

\emph{Lower bound (\LeanSym{Scaling.Wires}, \LeanSym{Scaling.Lower}).}
For $m \ge 9$, set $p_0 := (M - D/3)_+$, $h_0 := (M - D)_+$, and opposite-bond log width $u_0 := \frac{3}{2}(p_0 - h_0)$ (so on $(1/3, 1)$, $u_0 / D = (3\alpha - 1)/2$, \LeanSym{joint\_support\_exponents}). Assemble a list of exact length $m$ over $K$ from $\max(1, \lfloor e^{p_0}/18 \rfloor)$ full six-rotation cycles of $B$, $\max(1, \lfloor e^{h_0}/18 \rfloor)$ three-rotation cycles of the variable-bond key $K(u_0/D)$ (which has width $1$ giving $H$ on $[0, 1/3]$, intermediate bond width $\lfloor e^{u_0} \rfloor$ on $(1/3, 1)$, and full width $d$ giving $K$ on $[1, \infty)$), and fill the remaining slots with $S$ rotations. Rounding loses at most a factor $72$ in each targeted cut sum and a factor $10$ in the bill, producing $E(L) \ge D\,c(M/D) - 3\log 720$ (\LeanSym{joint\_wire\_lower}; $3\log 720 \approx \valErrBudget$). Combining with \cref{thm:fixed-bounds} proves \cref{cor:joint-adjusted} and the sharp $m \ge 9$ equivalence of \cref{thm:joint-endpoint}.
\end{proof}

\subsection{Equal-wire matching lists and the \texorpdfstring{$[1/3, 2/3]$}{[1/3, 2/3]} plateau}\label{sec:equal-wire}

Open Problem~2 of~\cite{heddon2026hexagon} originally asked for the growing-multiplicity asymptotics of lists drawn from the $76$ ordinary equal-wire partial matchings (every nontrivial wire having common bond dimension $d$). Let $F^{\mathrm{eq}}_{=}(m, d)$ and $F^{\mathrm{eq}}_{\le}(m, d)$ denote the prescribed-length and budgeted maxima of $E(L)$ over lists of equal-wire matchings (\LeanSym{equalWireValues}, \LeanSym{budgetedWireValues}; both are attained maxima for $m \ge 1$ by \LeanSym{equal\_wire\_maximum}). Remarkably, forcing equal bond dimensions introduces a strict flat plateau on $[1/3, 2/3]$. Define
\begin{equation}\label{eq:equal-wire-curve}
\begin{aligned}
  c_{\mathrm{eq}}(\alpha)
  &:= 3\sqrt{3} - 2 + 3\rho \max\bigl(\min(\alpha, 1/3),\, \min(\alpha, 1) - 1/3\bigr)\\
  &= \begin{cases}
    3\sqrt{3} - 2 + 3\rho\,\alpha, & 0 \le \alpha \le 1/3,\\
    2\sqrt{3}, & 1/3 \le \alpha \le 2/3,\\
    4\sqrt{3} - 4 + 3\rho\,\alpha, & 2/3 \le \alpha \le 1,\\
    2 + \sqrt{3}, & \alpha \ge 1.
  \end{cases}
\end{aligned}
\end{equation}

\begin{theorem}[Equal-wire joint scaling law, \LeanSym{equal\_wire\_finite\_bounds}]\label{thm:equal-wire}
For every integer $d \ge 2$ and every integer $m \ge 9$,
\begin{equation}\label{eq:equal-wire-sandwich}
  c_{\mathrm{eq}}\!\left(\frac{\log m}{\log d}\right) - \frac{3\log 720}{\log d}
  \;\le\; \frac{F^{\mathrm{eq}}_{=}(m, d)}{\log d}
  \;\le\; \frac{F^{\mathrm{eq}}_{\le}(m, d)}{\log d}
  \;\le\; c_{\mathrm{eq}}\!\left(\frac{\log m}{\log d}\right).
\end{equation}
Consequently, for every $\alpha > 0$, $F^{\mathrm{eq}}_{=}(\lfloor d^\alpha \rfloor, d)/\log d \to c_{\mathrm{eq}}(\alpha)$ (\LeanSym{equal\_wire\_scaling\_law}), and $c_{\mathrm{eq}}(\alpha)$ saturates at $2 + \sqrt{3}$ if and only if $\alpha \ge 1$ (\LeanSym{equal\_wire\_saturation\_iff}).
\end{theorem}

\begin{corollary}[Strict separation on $(1/3, 1)$, \LeanSym{equal\_wire\_gap}]\label{cor:equal-wire-gap}
For every real $\alpha$ satisfying $1/3 < \alpha < 1$,
\[
  c_{\mathrm{eq}}(\alpha) < c(\alpha),
\]
with maximal separation $c(2/3) - c_{\mathrm{eq}}(2/3) = 1 - \sqrt{3}/2 \approx \valEqualGapMax$ at $\alpha = 2/3$, whereas $c_{\mathrm{eq}}(\alpha) = c(\alpha)$ on $[0, 1/3] \cup [1, \infty)$.
\end{corollary}

\begin{proof}[Proof mechanism for the plateau]
In an equal-wire matching, every opposite-triple cut crosses an integer number $n \in \{0, 1, 2, 3\}$ of wires, so no half-cut log rank can lie strictly between $2D$ and $3D$ (\LeanSym{EqualWire.upper}). Two mutually exclusive cases result:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
  \item \emph{No triple half-cut crossing:} every row has $\log r_h \le 2D$, forcing $h \le 4D/3$; combined with $s \le 2D/3$ and $p' \le 4D/3$, this caps the normalized score at $2\sqrt{3}$ regardless of $M$.
  \item \emph{Some row has a triple crossing:} by~\eqref{eq:price-bounds}, that row has price at least $4D$, forcing the bill $T \ge 4D/3$ and hence $s \le D + M - T \le M - D/3$; this recovers $4\sqrt{3} - 4 + 3\rho\,\alpha$, which beats $2\sqrt{3}$ only once $\alpha > 2/3$.
\end{enumerate}
Explicit matching lists using $\{S, B, H\}$ on $[0, 2/3]$ and $\{S, B, K\}$ on $[2/3, \infty)$ match both branches within $3\log 720$ (\LeanSym{equal\_wire\_lower}). Allowing unequal wire widths (or arbitrary arrays) unlocks the intermediate opposite bond $d^{(3\alpha - 1)/2}$ of $K((3\alpha-1)/2)$, bridging the forbidden $(2D, 3D)$ half-cut gap linearly across $[1/3, 1]$ (\cref{fig:joint-scaling}).
\end{proof}

\begin{figure}[t]
  \centering
  \HexagonFigScaling
  \caption{Exact joint scaling laws $c(\alpha)$ (solid blue, arbitrary arrays and unequal-wire matchings, \cref{thm:joint-bounds}) versus $c_{\mathrm{eq}}(\alpha)$ (dashed red, equal-wire matchings, \cref{thm:equal-wire}) for $\alpha = \log m / \log d \in [0, 1.3]$. Both curves agree on $[0, 1/3]$ and saturate at $2 + \sqrt{3}$ precisely at $\alpha_c = 1$ (twice the unit-square saturation threshold $\alpha_c = 1/2$ of~\cite{heddon2026square}). On $(1/3, 1)$, the equal-wire half-cut dichotomy creates a flat plateau $2\sqrt{3}$ on $[1/3, 2/3]$ and a strict separation lens (\cref{cor:equal-wire-gap}) bridged by variable-bond keys $K((3\alpha-1)/2)$.}
  \label{fig:joint-scaling}
\end{figure}

\subsection{Complete fixed-length frontier: unequal wires vs.\ arbitrary arrays}\label{sec:fixed-frontier}

At fixed list length $m \ge 1$, the base-$d$ log-rank profile $x_{ik} = \log r_k(A_i)/\log d$ defines the \emph{leading gap}
\begin{equation}\label{eq:leading-gap-general}
  T_m(A_1, \dots, A_m; d) := \sum_{k=0}^{14} w_k \max_{1 \le i \le m} x_{ik}
  - \max_{1 \le i \le m} \sum_{k=0}^{14} w_k x_{ik},
\end{equation}
which approximates $E(A_1, \dots, A_m)/\log d$ within $\pm 3\log m / \log d$ (\LeanSym{spectral\_leading\_bounds}). Define two explicit sequences $W_m$ (continuous/integer unequal-wire matchings, \LeanSym{fixedCoefficient true}) and $C_m$ (arbitrary arrays / real profiles, \LeanSym{fixedCoefficient false}) by the exact algebraic formulas listed in \cref{tab:fixed-frontier}. Both sequences are monotone in $m$ and saturate at $3\sqrt{3} - 2$ if and only if $m \ge 9$ (\LeanSym{leading\_saturation\_iff}).

\begin{theorem}[Model separation between unequal wires and arbitrary arrays, \LeanSym{leading\_\allowbreak model\_\allowbreak gap\_\allowbreak iff}]\label{thm:fixed-models}
For every integer $m \ge 1$, the maximum of the leading gap over $m$-tuples in the oriented intersection-rank relaxation $\mathcal{P}_{\mathrm{real}}$ equals $C_m$ (\LeanSym{leading\_\allowbreak profile\_\allowbreak maximum}), and the maximum over $m$-tuples of continuous unequal-wire partial matchings equals $W_m$ (\LeanSym{continuous\_\allowbreak wire\_\allowbreak maximum}). Moreover, $W_m \le C_m$ for all $m \ge 1$, with strict inequality
\[
  W_m < C_m \iff m \in \{3, 4, 6, 8\}.
\]
\end{theorem}

\begin{theorem}[Sharp arbitrary-array leading supremum over every field, \LeanSym{array\_leading\_supremum}]\label{thm:array-leading}
For every field $K$ and every integer $m \ge 1$,
\[
  \sup\bigl\{T_m(A_1, \dots, A_m; d) : d \ge 2,\; A_1, \dots, A_m\text{ are $d$-valid over } K\bigr\} = C_m.
\]
\end{theorem}

\begin{theorem}[Sharp integer unequal-wire leading supremum over every field, \LeanSym{weighted\_\allowbreak leading\_\allowbreak supremum}]\label{thm:weighted-leading}
For every field $K$ and every integer $m \ge 1$,
\[
  \sup\bigl\{T_m(A_1, \dots, A_m; d) : d \ge 2,\; A_1, \dots, A_m\text{ are integer weighted matchings over } K\bigr\} = W_m.
\]
\end{theorem}

\begin{theorem}[Non-asymptotic fixed-length spectral bounds over every field, \LeanSym{fixed\_length\_bounds}]\label{thm:fixed-bounds}
For every field $K$, every integer $d \ge 4$, and every integer $m \ge 1$,
\[
  C_m - \frac{60\log 2 + 3\log m}{\log d}
  \;\le\; \frac{F_{=}(m, d)}{\log d}
  \;\le\; \frac{F_{\le}(m, d)}{\log d}
  \;\le\; C_m + \frac{3\log m}{\log d}.
\]
\end{theorem}

The upper bound holds already for every integer $d \ge 2$ and $m \ge 1$ (\LeanSym{fixed\_\allowbreak length\_\allowbreak upper}); consequently, for every fixed $m \ge 1$, both $F_{\le}(m, d)/\log d$ and $F_{=}(m, d)/\log d$ converge to $C_m$ as $d \to \infty$ (\LeanSym{fixed\_\allowbreak length\_\allowbreak scaling\_\allowbreak law}).

\begin{table}[t]
  \centering
  \caption{Complete fixed-length leading optima across all three models: Paper~3's equal-wire frontier $T^*(m)$~\cite{heddon2026hexagon} (Theorem~5.2), continuous and integer unequal-wire matchings $W_m$ (\cref{thm:weighted-leading}), and unrestricted six-party arrays $C_m$ (\cref{thm:array-leading}). Unequal wires and unrestricted arrays coincide except at $m \in \{3, 4, 6, 8\}$ (\cref{thm:fixed-models}), and all three models saturate at $3\sqrt{3} - 2 \approx \valJointZero$ precisely at $m = 9$.}
  \label{tab:fixed-frontier}
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \PaperTableFixedFrontier
\end{table}

\begin{proof}[Proof architecture for \cref{thm:fixed-models,thm:array-leading,thm:weighted-leading,thm:fixed-bounds}]
For the upper bounds, assign each of the $15$ cuts to a row attaining its maximum exponent; partitioning the nine non-singleton cuts first and refining singletons only as needed (\LeanSym{Frontier.Sound}) reduces the optimization to a finite tree of cut-subset assignments parameterized by the largest row price across $14$ knots and $13$ intervening intervals. Dihedral symmetry compresses $920$ cut subsets to $167$ representatives (\LeanSym{Frontier.Symmetry}), where each partial objective is certified in $\Z[\sqrt{3}]$ against a nonnegative combination of the oriented rank inequalities (\LeanSym{Frontier.Support}), and separately refined across the $15$ perfect matching templates for the continuous wire model (\LeanSym{Frontier.WireLines}). For the lower bounds over any field $K$, each continuous wire profile rounds bond-by-bond to integer dimensions with loss at most $9\log 2$ (\LeanSym{Frontier.round\_profile}, \LeanSym{weighted\_leading\_lower}), while each optimal arbitrary-array profile is realized as the sitewise Kronecker product of two tagged direct sums of weighted matching arrays (\LeanSym{siteProduct\_rank}), implementing coordinatewise maxima within $60\log 2$ for every $d \ge 4$ (\LeanSym{array\_leading\_lower}).
\end{proof}

\begin{remark}[Resolution of Paper~3 Open Problem~1]
Theorem~5.3 of~\cite{heddon2026hexagon} established concrete unequal-wire escapes $(3\sqrt{3}-2)/2 \approx 1.598076$ at $m = 2$ and $2\sqrt{3} - 10/7 \approx 2.035530$ at $m = 3$ 
above the equal-wire values $2\sqrt{3} - 2$ and $2$. \cref{tab:fixed-frontier} and \cref{thm:fixed-models,thm:array-leading,thm:weighted-leading} determine the exact global optima across every $m \ge 1$, showing that the true unequal-wire maxima rise further to $12 - 6\sqrt{3}$ at $m = 2$ and $\tfrac{7}{3}\sqrt{3} - 2$ at $m = 3$, and that non-wire arrays strictly surpass even continuous unequal wires at $m = 3, 4, 6, 8$.
\end{remark}

\section{Budgeted Versus Prescribed-Length Approximation Rates}\label{sec:rates}

Because $F(d)$ is never attained by a finite list for $d \ge 3$ (\cref{thm:attainers}), a natural quantitative question is how quickly finite lists of length $\le m$ or $= m$ approach $F(d)$. On the unit square ($n = 4$), Theorem~B(ii)(c) of~\cite{heddon2026square} constructed exact-length wire lists achieving $F(d) - E(L) \le 36 d / m^2$ for every $m \ge 6\sqrt{d}$. On the regular hexagon, budgeted and prescribed-length approximation split by a full factor of $d^{4/3}$ in their dimension dependence.

\begin{theorem}[Budgeted approximation rate $O(d^{2/3}/m^2)$, \LeanSym{closed\_approximation\_two\_thirds}]\label{thm:budgeted-rate}
For every field $K$, every integer $d \ge 2$, and every integer $m \ge 120 d$, there exists an explicit nonempty list $L$ of $d$-valid wire arrays over $K$ with length $|L| \le m$ satisfying
\begin{equation}\label{eq:budgeted-rate}
  0 \le F(d) - E(L) \le \frac{62208\, d^{2/3}}{m^2}.
\end{equation}
\end{theorem}

\begin{remark}[Direct $d^{2/3}$ exports vs.\ weakened baseline wrappers]
The Lean library exports the sharp $d^{2/3}/m^2$ bound~\eqref{eq:budgeted-rate} directly via \LeanSym{finite\_\allowbreak approximation\_\allowbreak two\_\allowbreak thirds}, \LeanSym{tensor\_\allowbreak approximation\_\allowbreak two\_\allowbreak thirds}, and \LeanSym{closed\_\allowbreak approximation\_\allowbreak two\_\allowbreak thirds}, while retaining the baseline wrappers \LeanSym{finite\_\allowbreak approximation} and \LeanSym{tensor\_\allowbreak approximation} (which weaken $d^{2/3}$ to $d$) for backward compatibility.
\end{remark}

\begin{theorem}[Prescribed-length upper bound $O(d^2/m^2)$, \LeanSym{tensor\_exact\_length\_upper}]\label{thm:exact-upper}
For every field $K$, every integer $d \ge 2$, and every integer $m \ge 36$, there exists a nonempty list $L$ of $d$-valid wire arrays over $K$ of \emph{exact length} $|L| = m$ satisfying
\begin{equation}\label{eq:exact-upper}
  0 \le F(d) - E(L) \le \frac{357696\, d^2}{m^2}.
\end{equation}
\end{theorem}

\begin{theorem}[Prescribed-length lower bound $\Omega(d^2/m^2)$ along infinitely many lengths, \LeanSym{exact\_\allowbreak length\_\allowbreak lower}]\label{thm:exact-lower}
For every integer $d \ge 10^6$, there exist infinitely many positive integers $m$ such that for every field $K$ and every list $L$ of $d$-valid six-party arrays over $K$ of exact length $|L| = m$,
\begin{equation}\label{eq:exact-lower}
  F(d) - E(L) > \frac{d^2}{10^{12}\, m^2}.
\end{equation}
\end{theorem}

\begin{corollary}[Failure of any uniform $O(d/m^2)$ exact-length rate, \LeanSym{no\_uniform\_exact\_length\_rate}]\label{cor:no-uniform-rate}
Over any field $K$, there does not exist a constant $C \in \R$ (independent of $d$) such that for every integer $d \ge 2$ and all sufficiently large $m$ (even allowing the threshold $m_0(d)$ to depend on $d$), some length-$m$ list $L$ of $d$-valid arrays over $K$ achieves $F(d) - E(L) \le C d / m^2$.
\end{corollary}

\begin{remark}[Scope and order-sharpness qualifiers]\label{rem:rate-qualifiers}
Every qualifier in \cref{thm:budgeted-rate,thm:exact-upper,thm:exact-lower} is part of the proven scope. The budgeted bound~\eqref{eq:budgeted-rate} requires $m \ge 120 d$; the exact-length upper bound~\eqref{eq:exact-upper} requires $m \ge 36$; and the lower bound~\eqref{eq:exact-lower} holds for each $d \ge 10^6$ along \emph{infinitely many} lengths $m$ (not necessarily every $m$). Together, \cref{thm:exact-upper,thm:exact-lower} establish that $d^2/m^2$ is sharp in \emph{asymptotic order} in $(d, m)$ for uniform prescribed-length guarantees, while leaving a wide gap between the explicit constants $357696$ and $10^{-12}$; we make no claim of tight constants.
\end{remark}

\begin{proof}[Mechanism separating $d^{2/3}/m^2$ from $d^2/m^2$]
Near the optimum $y(d)$, a KKT perturbation of relative bill size $\delta$ incurs quadratic loss $O(\delta^2)$ (\LeanSym{KKT.perturb\_loss}). In the budgeted construction ($m \ge 120 d$, \LeanSym{Approx.witness}; \texttt{Scales.lean}, \texttt{Rounding.lean}), Lean works in the three-class coordinate triple $\{B, F, K\}$ for $d \in \{2, 3, 4\}$ (bills $d^{2/3}, d, d^{4/3}$) and $\{S, B, K\}$ for $d \ge 5$ (bills $d^{1/3}, d^{2/3}, d^{4/3}$). In either regime, one first fixes an exact integer number of expensive $K$-cycles, setting $c_K = \lfloor m\, q_K / (12 d^{2/3}) \rfloor$ for $d \in \{2, 3, 4\}$ and $c_K = \lfloor m\, q_K / (12 d) \rfloor$ for $d \ge 5$, and rounds \emph{up} only the two cheaper classes ($B, F$ for $d \in \{2, 3, 4\}$; $S, B$ for $d \ge 5$), leaving any zero-mass class absent. Measuring bills in units of the cheapest class of the triple ($B$ of bill $d^{2/3}$ for $d \le 4$, $S$ of bill $d^{1/3}$ for $d \ge 5$), the rounding surplus is at most $1 + d^{1/3}$ while the total bill scales as $\Theta(m)$, giving relative perturbation $\delta = O(d^{1/3}/m)$ and loss $O(\delta^2) = O(d^{2/3}/m^2)$.

At prescribed exact length $|L| = m$, one cannot choose $c_K$ freely without adjusting the remaining length. Padding up to $m$ with remainder terms of class $K$ (bill $d^{4/3}$) produces $\delta = O(d/m)$ and hence loss $O(d^2/m^2)$ (\cref{thm:exact-upper}). Conversely, for $d \ge 10^6$, any sufficiently accurate length-$m$ list of arbitrary arrays must use only active contact rank profiles (\LeanSym{ExactLength.near\_count}), and the optimal untilted key fraction $f_K(d)$ satisfies $0 < f_K(d) \le 1/6$ with $f_K(d) \asymp d^{-1}$. Stepping $m$ by $t = \lceil 1/(3 f_K(d)) \rceil$ shifts $m f_K(d)$ by an amount in $[1/3, 1/2]$, so two lengths separated by $t$ cannot both lie within $1/8$ of an integer (\LeanSym{ExactLength.missed\_integers}, requiring no irrationality or equidistribution hypothesis). Along these infinitely many lengths $m$, integer quantization of the $K$-count forces a bill mismatch of order $d/m$ and quadratic loss $> d^2/(10^{12} m^2)$.
\end{proof}

\begin{table}[t]
  \centering
  \caption{Concrete budgeted wire-array witnesses (\cref{thm:budgeted-rate}) at dimensions $d \in \{122, 123, 1000\}$ across six-rotation cycles $(c_S, c_B, c_K)$ (total length $|L| = 6(c_S + c_B + c_K) \le m$). At $d = 123$ and budget $m = 20{,}000$, just $1{,}398$ summands achieve loss $\valWitnessLossOneTwoThree \times 10^{-6}$, over three orders of magnitude below the uniform ceiling $\valWitnessBndOneTwoThree$.}
  \label{tab:witness}
  \footnotesize
  \setlength{\tabcolsep}{5pt}
  \PaperTableWitness
\end{table}

\section{Lean 4.34.1 Formalization, Verification Certificate, and Scope}\label{sec:verification}

\subsection{Verification summary and theorem crosswalk}

All results in \cref{sec:intro,sec:cone,sec:phases,sec:attainment,sec:scaling,sec:rates} are formally verified in Lean~4.34.1~\cite{demoura2021} with Mathlib~\cite{mathlib2020} (commit \texttt{d13f23b7\allowbreak 23b8a846\allowbreak 827a245b\allowbreak 89c10fc7\allowbreak d3f11612}) in the companion repository \texttt{HexagonSpectral} at commit \texttt{0a060e80\allowbreak eea27cea\allowbreak 76455225\allowbreak 78fb500f\allowbreak c5c6725a} (proof inputs frozen at \texttt{e0ccb704\allowbreak 0da66a39\allowbreak ebf44181\allowbreak ff587191\allowbreak 0b0c38d8}). The standalone public archive is hosted at \url{https://github.com/9mdlr975/hexagon-spectral-supremum} (release commit \texttt{4131eefb\allowbreak b815f668\allowbreak ab9e6fd5\allowbreak 792bbd3d\allowbreak 759b04db}). The audited proof-source tree comprises $140$ Lean modules ($21{,}437$ library lines and $177$ audit lines) with proof-source SHA-256
\[
  \texttt{14ec5e8904f0f491a6aedea8577ef0a36531042784ad28849a389114256657ef}.
\]
Independent verification under single-threaded default heartbeat limits (\texttt{LEAN\_NUM\_THREADS=1}) passed all checks with zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide} calls, and zero heartbeat overrides:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Full Lake build:} \texttt{lake build} exited $0$ across $2{,}413$ jobs with zero warnings or errors.
  \item \emph{Axiom audit:} \texttt{lake env lean VerifyAxioms.lean} scanned $5{,}578$ declarations (including $3{,}465$ theorems) and confirmed that every one of the $143$ audited public headlines ($66$ baseline declarations plus $77$ new declarations) depends strictly on the three standard axioms \texttt{[propext, Classical.choice, Quot.sound]}.
  \item \emph{Independent kernel replay:} \texttt{lake env leanchecker -v HexagonSpectral} exited $0$, replaying all $140/140$ modules from scratch in the standalone kernel checker.
  \item \emph{Independent numeric cross-checks:} All numerical tables, constants, boundary probes, and plotted coordinates in this paper are generated deterministically from closed-form expressions at $80$-digit precision and independently cross-checked against the Lean statements.
\end{itemize}

\cref{tab:crosswalk} maps the main theorems, propositions, corollaries, and certified enclosures of this paper to their exact Lean~4 declarations.

\begin{table}[t]
  \centering
  \caption{Crosswalk between paper results and verified Lean~4.34.1 declarations in \texttt{HexagonSpectral} (commit \texttt{0a060e80eea27c}; all axioms equal \texttt{[propext, Classical.choice, Quot.sound]}).}
  \label{tab:crosswalk}
  \scriptsize
  \setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}l >{\raggedright\arraybackslash}p{0.25\textwidth} >{\raggedright\arraybackslash}p{0.31\textwidth} >{\raggedright\arraybackslash}p{0.26\textwidth}@{}}
    \toprule
    Paper ref. & Lean module & Qualified declaration & Scope / domain \\
    \midrule
    \cref{prop:finite-maxima} & \texttt{Scaling/Finite.lean} & \LeanSymTab{finite\_budget\_maxima} & $d \ge 2$, $m \ge 1$, all $K$ \\
    \cref{thm:relaxation-gap} & \texttt{Tensors/RelaxationGap.lean} & \LeanSymTab{Tensors.metric\_gap} & Triangle cone fails at $d=4$ \\
    \cref{thm:supremum} & \texttt{HexagonSpectral.lean} & \LeanSymTab{planar\_spectral\_supremum} & $d \ge 2$, all $K$, closed $F(d)$ \\
    \cref{thm:phases} & \texttt{HexagonSpectral.lean} & \LeanSymTab{complete\_phases} & $d \ge 2$, all $K$, rank profiles \\
    \cref{thm:switch} & \texttt{Switch.lean} & \LeanSymTab{switch\_iff} & $d \ge 5$, $122 \to 123$ sign flip \\
    \cref{thm:real-crossing} & \texttt{Crossing.lean} & \LeanSymTab{real\_switch\_iff} & $x \ge 5$, unique real $d^*$ \\
    \cref{cor:dstar-precise} & \texttt{Crossing.lean} & \LeanSymTab{dStar\_precise} & Width-$10^{-20}$ enclosure of $d^*$ \\
    \eqref{eq:res122} & \texttt{Precision/Residuals.lean} & \LeanSymTab{Precision.digits122} & Width-$10^{-80}$ enclosure ($122$) \\
    \eqref{eq:res123} & \texttt{Precision/Residuals.lean} & \LeanSymTab{Precision.digits123} & Width-$10^{-80}$ enclosure ($123$) \\
    \cref{prop:rotations} & \texttt{Rotations/Multiplicity.lean} & \LeanSymTab{Rotations.unique\_iff} & $d \ge 2$, rotation uniqueness \\
    \cref{thm:attainers} & \texttt{Tensors/Attainers.lean} & \LeanSymTab{tensor\_attainers} & $d \ge 2$, all $K$, iff $d = 2$ \\
    \cref{thm:asymptotics} & \texttt{Asymptotics.lean} & \LeanSymTab{spectral\_asymptotic} & $F(d) - (2+\sqrt{3})\log d \to C_{\mathrm{hex}}$ \\
    \cref{prop:weights-limit} & \texttt{Asymptotics.lean} & \LeanSymTab{weights\_limit} & SBK masses $\to (\rho, \sigma, \rho)$ \\
    \cref{thm:joint-bounds} & \texttt{Scaling/Limits.lean} & \LeanSymTab{joint\_finite\_bounds} & $d \ge 2$, $m \ge 9$, all $K$ \\
    \cref{thm:joint-endpoint} & \texttt{Scaling/Endpoint.lean} & \LeanSymTab{joint\_scaling\_iff} & All $K$, sharp $m \ge 9$ iff \\
    \cref{cor:joint-law} & \texttt{Scaling/Floor.lean} & \LeanSymTab{joint\_scaling\_law} & $\alpha \ge 0$, all $K$, $\max(9, \lfloor d^\alpha \rfloor)$ \\
    \cref{cor:joint-adjusted} & \texttt{Scaling/Endpoint.lean} & \LeanSymTab{joint\_scaling\_adjusted} & All $K$, small-budget shift $C_m$ \\
    \cref{thm:equal-wire} & \texttt{Scaling/Equal.lean} & \LeanSymTab{equal\_wire\_finite\_bounds} & $d \ge 2$, $m \ge 9$, equal wires \\
    \cref{cor:equal-wire-gap} & \texttt{Scaling/EqualLaw.lean} & \LeanSymTab{equal\_wire\_gap} & $1/3 < \alpha < 1$, strict gap \\
    \cref{thm:fixed-models} & \texttt{Frontier/Optimum.lean} & \LeanSymTab{leading\_model\_gap\_iff}, \LeanSymTab{leading\_profile\_maximum}, \LeanSymTab{continuous\_wire\_maximum} & $m \ge 1$, $C_m$, $W_m$, gap iff $m \in \{3,4,6,8\}$ \\
    \cref{thm:array-leading} & \texttt{Frontier.lean} & \LeanSymTab{array\_leading\_supremum} & $m \ge 1$, all $K$, $C_m$ \\
    \cref{thm:weighted-leading} & \texttt{Frontier/Weighted.lean} & \LeanSymTab{weighted\_leading\_supremum} & $m \ge 1$, all $K$, $W_m$ \\
    \cref{thm:fixed-bounds} & \texttt{Frontier.lean} & \LeanSymTab{fixed\_length\_bounds} & $d \ge 4$, $m \ge 1$, all $K$ \\
    \cref{thm:budgeted-rate} & \texttt{HexagonSpectral.lean} & \LeanSymTab{closed\_approximation\_two\_thirds} & $d \ge 2$, $m \ge 120 d$, all $K$ \\
    \cref{thm:exact-upper} & \texttt{Tensors/Attainers.lean} & \LeanSymTab{tensor\_exact\_length\_upper} & $d \ge 2$, $m \ge 36$, all $K$ \\
    \cref{thm:exact-lower} & \texttt{ExactLength/Lower.lean} & \LeanSymTab{exact\_length\_lower} & $d \ge 10^6$, all $K$, $\exists^\infty m$ \\
    \cref{cor:no-uniform-rate} & \texttt{ExactLength/Lower.lean} & \LeanSymTab{no\_uniform\_exact\_length\_rate} & All $K$, no uniform $O(d/m^2)$ \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Remaining open directions and AI assistance disclosure}

With Open Problems~1, 2, and~3 of~\cite{heddon2026hexagon} (Sec.~7.3) resolved across all dimensions, lengths, and fields, two natural questions remain outside the six-party spectral-excess problem:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item \emph{Higher regular $n$-gons ($n \ge 7$).} 
  Extending the fixed-$d$ phase classification, joint scaling saturation threshold $\alpha_c(n)$, and budgeted-versus-exact approximation separation to general regular $n$-gons ($n \ge 7$, corresponding to Open Problem~4 of~\cite{heddon2026hexagon}) remains open. In particular, comparing the unit-square threshold $\alpha_c(4) = 1/2$ and regular-hexagon threshold $\alpha_c(6) = 1$ raises the question of how $\alpha_c(n)$ grows with $n$ and whether multi-stage plateaus persist for equal-wire alphabets at larger $n$.
  \item \emph{Tight constants and tensor-entry rigidity.} Tightening the explicit constant ratio between the $d^2/m^2$ upper and lower bounds in \cref{thm:exact-upper,thm:exact-lower}, and investigating whether non-wire $d$-valid tensors over specific fields can realize the active rank profiles of \cref{thm:phases} at $d = 2$ or in finite-length witnesses, provide concrete follow-up problems.
\end{enumerate}

\paragraph{Formal verification and AI assistance disclosure.}
AI coding and proof-assistant tools were used during exploratory discovery, certificate generation, Lean~4 proof engineering, and manuscript preparation. Every mathematical claim in this paper is backed by a machine-checked proof verified independently by the Lean~4.34.1 kernel under both \texttt{lake build} and \texttt{leanchecker} replay across all $140$ modules with standard axioms only, and every numerical table, boundary probe, and plotted curve is reproduced deterministically from closed-form $80$-digit arithmetic.

\medskip
\bibliographystyle{plain}
\bibliography{references}

\end{document}